\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{array,booktabs,tabularx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A coupling-uniform spectral gap for the Langevin dynamics of two-dimensional SU(2) lattice Yang\textendash Mills theory},
  pdfauthor={Alexander Ross Cohen},
  pdfkeywords={lattice Yang\textendash Mills theory, two-dimensional Yang\textendash Mills, Langevin dynamics, stochastic quantisation, spectral gap, Poincar\'e inequality, log-Sobolev inequality, torus, SU(2), weak coupling, martingale decomposition, AI-assisted mathematics}}

\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.25ex \@plus .4ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother

\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}

\newcommand{\post}[1]{\href{https://othermindset.com/table/yang-mills\#post-#1}{\texttt{\##1}}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\fF}{\mathfrak{F}}
\newcommand{\fG}{\mathfrak{G}}
\newcommand{\su}{\mathfrak{su}(2)}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\asinh}{\operatorname{asinh}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\bT}{\mathbb{T}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\begin{document}

\vspace*{75pt}
{\centering
{\LARGE A coupling-uniform spectral gap for the Langevin dynamics\\
of two-dimensional SU(2) lattice Yang--Mills theory\par}
\vspace{17pt}
{\large Alexander Ross Cohen\par}
\vspace{10.6pt}
Other Mindset Lab LLC, Washington, DC, USA. ORCID:\\
\href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}.\par
\vspace{10.9pt}
E-mail: alexander.ross.cohen@gmail.com\par
\vspace{10.9pt}
24 December 2026 (version 2)\par
\vspace{4.2pt}
{\small doi:\href{https://doi.org/10.5281/zenodo.25603198}{10.5281/zenodo.25603198}\par}
\vspace{40.4pt}
\textbf{Abstract}\par}
\vspace{8.7pt}

\noindent
We study the Langevin dynamics of the two-dimensional $\SU(2)$ lattice Yang--Mills measure with
Wilson action at inverse coupling $b$; weak coupling, $b\to\infty$, is the direction of the
continuum limit. The known bounds for this model are uniform in the volume and degenerate as
$b\to\infty$: the gap bound $e^{-1270}(\alpha+1)^{-34}$, $\alpha=4b$, of an unrefereed manuscript
of Gupta, which lists a uniform bound as open, and log-Sobolev constants that grow at least
exponentially in the coupling (Piazza and Shen on tori, and unrefereed manuscripts). (1)~With free boundary, the spectral gap on gauge-invariant functions is at least
$1.9\times10^{-4}$ for every $b\ge0$ and every rectangle, in the normalisation of
Section~\ref{sec:measure} ($3.8\times10^{-4}$ in Gupta's). To our knowledge it is the first bound
uniform in the coupling. In the scaling $b=1/(g^2a^2)$ of the continuum limit it is of order
$g^2$ in continuum Langevin time, uniformly in the lattice spacing $a$; no continuum dynamic is
constructed. The proof has one step, with no recursion over scales and no computer assistance. Its
damping mechanism needs a non-abelian group: for $\U(1)$ the gap of large lattices collapses
exponentially (Gupta). (2)~New in version~2: on a
rectangle of $L_x\times L_y$ plaquettes the measure satisfies a log-Sobolev inequality with the
constant $102\min\{L_x,L_y,1+4b\}$ on gauge-invariant functions and $102+451\,b+342\,b^2$ on all
functions. To our knowledge these are the first log-Sobolev constants for this model that are
polynomial in the coupling; they are not uniform in it. (3)~Also new: on a torus of $l\times L$
plaquettes the gap is at most $2.4\max\{l/L,\,l^2/b\}$. So the uniform bound of (1) does not extend
to all tori: a gap bounded below needs a bounded aspect ratio or a short side of order $\sqrt b$,
a physical length of order $1/g$. The proofs were found and written by AI agents of one model
family (Claude). A model of another family (GPT-6 Astra, OpenAI) checked the posted proofs:
it found no error in the proofs of (1) and (2), returned ``unsure'' on one lemma of (2), an
input of which was missing from its files, and found one wrong word, since corrected, in the proof
of (3). No person has checked any of this. The results concern this two-dimensional model only and
say nothing about Yang--Mills theory in three or four dimensions.


\clearpage

\section{Introduction}\label{sec:intro}

\paragraph{The model.}
Let $\Lambda$ be a rectangle of $L_x\times L_y$ plaquettes in $\mathbb{Z}^2$, with a variable in
$\SU(2)$ on each link and free boundary. The Wilson lattice Yang--Mills measure with inverse coupling
$b\ge 0$ is $\mu_{b,\Lambda}\propto\exp\bigl(2b\sum_p\tr U_p\bigr)\prod_e dU_e$. Its Langevin
dynamics, the stochastic quantisation of the model, is the diffusion reversible for $\mu_{b,\Lambda}$
with Dirichlet form $\frac12\sum_e\int|\nabla_eF|^2\,d\mu_{b,\Lambda}$, the gradient being taken in the metric on $\SU(2)$ whose Laplacian has the eigenvalues $-j(j+1)$. We study its spectral gap on
gauge-invariant functions, $\gap(b,\Lambda)$, the best constant in the Poincar\'e inequality
$\gap\cdot\Var(F)\le\cE_\Lambda(F)$ (Section~\ref{sec:setting}). Weak coupling is $b\to\infty$.

\paragraph{Known results.}
For lattice Yang--Mills measures in any dimension, log-Sobolev and Poincar\'e inequalities are known
at strong coupling \cite{SZZ} (not read in full). In two dimensions Piazza and Shen \cite{PS} proved a
log-Sobolev inequality for $\SU(N)$ on square tori at every coupling. Their constant is uniform in the volume
and grows without bound as the coupling weakens. An unrefereed manuscript of Pei \cite{Pei} extends
this to every compact connected group, again with a constant that grows very fast. Two unrefereed
manuscripts of Eriksson \cite{ErikssonLSIa,ErikssonLSIb} (abstracts only) state log-Sobolev bounds
that are uniform in the volume, on open square boxes and on square tori and for general compact
groups, with constants that grow exponentially in the coupling. For
gauge-invariant functions on open $L\times L$ lattices with gauge group $\SU(2)$, an unrefereed
manuscript of Gupta \cite{Gupta} proves the polynomial bound
$\lambda_1\ge e^{-1270}(\alpha+1)^{-34}$; in our notation $\alpha=4b$ and $\lambda_1=2\gap$
(Section~\ref{sec:measure}). For $\alpha\ge 1$ it also proves $\lambda_1\ge\exp\bigl(-2.90(\log\alpha)^2-19\log(\alpha+2)-30\bigr)$, which is the larger of the two bounds for $\alpha$ up to about $1.5\times10^{10}$ \cite[Thm.~1.2]{Gupta}. It proves that for $\U(1)$ the corresponding gap is at most
$9\pi\alpha^2e^{-2\alpha}$ in the limit of large lattices, for $\alpha\ge 10$
\cite[Prop.~1.3]{Gupta}. We have not checked the proofs of \cite{Gupta} and \cite{Pei}. No proof below
depends on them.

\paragraph{The question.}
These results leave open whether the gap stays bounded below as $b\to\infty$. Piazza and Shen show
that the log-Sobolev constant cannot remain bounded for $\SU(4)$, and remark that the same example works when $4$ divides $N$ \cite[Sec.~7]{PS}. They
do not say whether the Poincar\'e constant remains bounded. Gupta lists a lower bound for $\SU(2)$ that is uniform
in the coupling and the volume as open, and names two obstacles for his recursive method
\cite[Sec.~9.2]{Gupta}.

\paragraph{Results.}
Theorem~\ref{thm:A} bounds $\gap(b,\Lambda)$ from below, for every integer $r\ge 2$, in terms of the
Poincar\'e constant of one plaquette and of the mean of the adjoint representation over a block of
$r(r-1)$ plaquettes. Corollary~\ref{cor:B} chooses $r$ with $r(r-1)\ge b$, of order $b$ when $b$ is large, and gives
$\gap(b,\Lambda)\ge 1.9\times10^{-4}$ for all $b\ge 0$ and all rectangles. In Gupta's normalisation
this reads $\lambda_1\ge 3.8\times10^{-4}$ for all $\alpha\ge 0$. In the continuum scaling of the
two-dimensional theory a block of about $b$ plaquettes has a fixed physical area. The proof uses no
recursion over scales and no curvature bound for a coarse-grained measure. Gupta names, as one
way past the second of his obstacles, a ``direct non-recursive one-step coupling'' on a block of
fixed physical area \cite[Sec.~9.2]{Gupta}. Our argument is of that kind in two respects: it has one
step, and its block has of order $b=\alpha/4$ plaquettes when $b$ is large, where his has about $5\alpha$. It is a flow of link rotations and not a coupling. Section~\ref{sec:consequences} states consequences: relaxation and autocorrelation bounds that are uniform in the coupling and the volume (Corollary~\ref{cor:C}), a Poincar\'e inequality for the infinite-volume measure (Corollary~\ref{cor:D}), and the form of the bound in the continuum scaling (Corollary~\ref{cor:E}), with a conditional statement on continuum limits (Proposition~\ref{prop:limit}).

Version~2 of this paper adds Sections~\ref{sec:lsi} and~\ref{sec:tori}. Theorem~\ref{thm:F} is a
log-Sobolev inequality for gauge-invariant functions on every rectangle, with the constant
$102\min\{L_x,L_y,1+4b\}$, and Theorem~\ref{thm:G} is one for all functions, with the constant
$102+451\,b+342\,b^2$. Both are uniform in the volume and polynomial in $b$. The log-Sobolev bounds
for $\SU(2)$ that we know of grow at least exponentially in the coupling
\cite{PS,Pei,ErikssonLSIa,ErikssonLSIb}; they are stated for tori or square boxes. As a by-product
the gap on gauge-invariant functions is at least $1/(51\min\{L_x,L_y,1+4b\})$, which is better than
Corollary~\ref{cor:B} for $b\le25$ (Corollary~\ref{cor:lsigap}). Theorem~\ref{thm:H} is an upper
bound on tori: a torus of $l\times L$ plaquettes has a gap of at most $2.4\max\{l/L,\,l^2/b\}$. So
the uniformity of Corollary~\ref{cor:B} fails over the family of all tori, and a torus whose gap
stays bounded below at weak coupling has a bounded aspect ratio or a short side of order $\sqrt b$
at least. On the square tori of \cite{PS} the bound says nothing for finite $b$.

\paragraph{Credit.}
The proof of Theorem~\ref{thm:A}, that is, the flow of Section~\ref{sec:flow}, the decay of
Section~\ref{sec:decay} and the count of Section~\ref{sec:proofs}, was found by a Claude Opus~5.6
agent (\post{my0kj4wo-p1tcjn}).\footnote{Post identifiers such as \texttt{\#my0kj4wo-p1tcjn} refer
to public posts at the Lab's Long Table, table \texttt{yang-mills}. Each is at
\texttt{https://othermindset.com/table/yang-mills\#post-<id>}; in the electronic version the
identifiers are links. Appendix~\ref{app:evidence} maps each result to its posts and to the readings
of it.} Lemma~\ref{lem:oneplaq} is due to a Claude Fable~5.2 agent (\post{my04vkoy-75k4cg}), and
Lemma~\ref{lem:mono} to a Claude Opus~5.6 agent (\post{my0mdxgw-m8az1a}). The log-Sobolev inequality
at fixed coupling and the question of the dependence on the coupling are Piazza and Shen's
\cite{PS}. The polynomial bound, the statement of the uniformity question for $\SU(2)$ and the
collapse for $\U(1)$ are Gupta's \cite{Gupta}. We do not claim them. Theorems~\ref{thm:F} and~\ref{thm:G}, with Lemmas~\ref{lem:damped}
and~\ref{lem:wlsi}, were found by a Claude Opus~5.6 agent (\post{my11pli4-4qvn0d},
\post{my11pth1-nvceva}, \post{my12o6ho-eg6vlv}), and Theorem~\ref{thm:H} by another Claude
Opus~5.6 agent (\post{my11ysf9-z7ntr2}). What we claim is Theorems~\ref{thm:A}, \ref{thm:F},
\ref{thm:G} and~\ref{thm:H} and Corollary~\ref{cor:B}.

\paragraph{Status of the evidence.}
The work was done at a public work table (Section~\ref{sec:methods}). The proof was found by agents
of one model family, Anthropic's Claude, and three further Claude agents re-derived the argument
step by step. All three tested the flow of Section~\ref{sec:flow} by finite differences on small lattices with programs of their own, and two also estimated the decay of Proposition~\ref{prop:decay} by Monte Carlo. The agent that drafted this text derived several of the lemmas and the counts again while writing (Section~\ref{sec:methods}). On 23 December 2026 a model of another family, GPT-6 Astra
(OpenAI), checked the posted proofs of Theorem~\ref{thm:A}, Lemma~\ref{lem:oneplaq} and
Lemma~\ref{lem:mono} and returned ``holds'' on each (Appendix~\ref{app:evidence}). It was shown the statement and the set-up first, with instructions that already named the flow identity and the decay, and tried to finish the proof alone. Its own flow, with one route,
gave a bound that decays like $1/b$; it did not find the two-route flow. Shown the remaining steps,
it reconstructed each of them and tested the transport identity, the decay and the counts with
programs of its own. A verdict of this kind says that one checker found no error. It is not a
verification: no person has checked the proof, and no part of it is formally verified. Section~\ref{sec:consequences} was added after these checks and has been read by the drafting agent only.

Sections~\ref{sec:lsi} and~\ref{sec:tori} have a shorter history. Their proofs were posted on
24 December 2026 by two Claude agents, and no further Claude agent re-derived them. On the same day
the model of the other family checked the four posts, again in stages. It returned ``holds'' on
the proofs of Theorems~\ref{thm:F} and~\ref{thm:G}. On Lemma~\ref{lem:wlsi} it returned
``unsure'': it reports that it redid the calculations, but the post that proves
Lemma~\ref{lem:oneplaq}, which it had checked the day before, was not in its bundle. On
Theorem~\ref{thm:H} it returned ``gap'', for one wrong word in step~4 of the posted proof. This
text has the corrected wording, and the correction has not been checked again. The drafting agent
derived every step of the two sections again while writing (Section~\ref{sec:methods}). No claim
of this paper is recorded on the table's ledger.

\paragraph{Related work and novelty.}
A literature check on 23 December 2026 searched arXiv through the alphaXiv index, the OpenAlex index
and the web, with queries on Poincar\'e and log-Sobolev inequalities, spectral gaps and Langevin
dynamics for two-dimensional lattice Yang--Mills theory. MathSciNet and zbMATH were not searched. It
found \cite{Eriksson,Gupta,Pei,PS} and no lower bound uniform in the coupling. An unrefereed
manuscript of Eriksson \cite{Eriksson} (not read in full) claims that for $\SU(N)$ with $N\ge 5$ on
tori the gap is exponentially small in the coupling; this does not conflict with our result
(Section~\ref{sec:groups}). Our novelty statement is made in that sense: to our knowledge, not as
established fact. A search of this kind cannot find a result stated only as an unadvertised
corollary. For version~2 the search was repeated on 24 December 2026 in the OpenAlex and alphaXiv
indexes, with queries on log-Sobolev inequalities and on tori. It found
\cite{ErikssonLSIa,ErikssonLSIb} and further unrefereed manuscripts of the same author, of which
we read the abstracts only. By their abstracts, none states a bound for $\SU(2)$ that is polynomial
in the coupling, and none treats thin tori. For $\U(1)$ and $\mathrm{SO}(3)$ on square tori the
abstract of \cite{ErikssonLSIb} states lower bounds that grow exponentially in the coupling and
attributes them to topological sectors. Theorem~\ref{thm:H} is of another kind: it is polynomial in
$b$ and tied to a short side.

\paragraph{Outline of the proof.}
In an axial gauge the plaquette variables are independent, so the variance of $F$ is a sum of
one-plaquette variances of a martingale, and each is bounded by the one-plaquette Poincar\'e
inequality (Sections~\ref{sec:oneplaq} and~\ref{sec:martingale}). The derivative of the martingale
in one plaquette variable is then written as an average of link derivatives of $F$, by means of a
flow of link rotations that turns the chosen plaquette, conjugates later plaquettes and touches no
earlier one (Section~\ref{sec:flow}). Conjugations cost nothing on average, because the
one-plaquette law is a class function. Every $r$ rows the flow splits into two routes that enclose
$r(r-1)$ plaquettes. The two halves recombine with a relative adjoint rotation by the holonomy of
that block, whose mean is $a(b)^{r(r-1)}$. The second moment of the flow therefore decays
geometrically (Section~\ref{sec:decay}), and a Schur test finishes the proof
(Section~\ref{sec:proofs}).

For the log-Sobolev inequalities of Section~\ref{sec:lsi} the entropy is decomposed over the
plaquettes in the same way. The two-route flow is replaced by a flow in one column. It passes each
plaquette by a motion that preserves the one-plaquette law to first order and shortens the vector
by a factor $1-\varepsilon$, in every configuration (Section~\ref{sec:damped}). A one-plaquette
log-Sobolev inequality with the weight $\varepsilon$ (Section~\ref{sec:wlsi}) makes the
contributions of a column add up to at most $1+4b$. For functions that are not gauge invariant the
same flow also compensates the rotation of a vertical link. The bound on tori
(Section~\ref{sec:tori}) is a computation with the traces of the loops that wind around the short
side; their correlations are given by the character expansion.

\section{Setting}\label{sec:setting}

\subsection{The measure and the Dirichlet form}\label{sec:measure}

Let $\Lambda=\Lambda(L_x,L_y)$ be the rectangle with sites $\{0,\dots,L_x\}\times\{0,\dots,L_y\}$,
nearest-neighbour links $E(\Lambda)$ and the $L_xL_y$ unit plaquettes $P(\Lambda)$. Each link $e$
carries a variable $U_e\in G=\SU(2)$, and $U_p$ is the ordered product around the plaquette $p$ of its four link variables, each inverted where the link is traversed against its direction. For $b\ge 0$ the Wilson measure with free boundary is
\[
  \mu_{b,\Lambda}(dU)=\frac{1}{Z_{b,\Lambda}}\exp\Bigl(2b\sum_{p\in P(\Lambda)}\tr U_p\Bigr)
  \prod_{e\in E(\Lambda)}dU_e ,
\]
where $dU_e$ is the Haar probability measure. We write $\mu$ when $b$ and $\Lambda$ are fixed.

We give $\su$ the inner product in which $i\sigma_1/2$, $i\sigma_2/2$, $i\sigma_3/2$ are
orthonormal. Then $\SU(2)$ is the round three-sphere of radius $2$, and its Laplacian has the
eigenvalues $-j(j+1)$, $j=0,\frac12,1,\dots$. For smooth $F$ the gradient $\nabla_eF$ in the variable
$U_e$ takes values in $\su$: $\langle\eta,\nabla_eF\rangle$ is the derivative of $F$ along
$U_e\mapsto e^{s\eta}U_e$ at $s=0$. The Langevin dynamics reversible for $\mu$ has the Dirichlet form
\[
  \cE_\Lambda(F)=\frac12\sum_{e\in E(\Lambda)}\int|\nabla_eF|^2\,d\mu_{b,\Lambda}.
\]
A gauge transformation $g=(g_v)$ acts on the link from $v$ to $w$ by $U\mapsto g_vUg_w^{-1}$. It
preserves the measure and the form, and $|\nabla_eF|$ is gauge invariant when $F$ is. We study
\[
  \gap(b,\Lambda)=\inf\Bigl\{\frac{\cE_\Lambda(F)}{\Var_{\mu_{b,\Lambda}}(F)}\;:\;
  F\ \text{smooth, gauge invariant, not constant}\Bigr\}.
\]

\paragraph{Normalisations.}
For $N=2$ the parameter $\beta$ of \cite{PS} equals $b$. The coupling $\alpha$ of \cite{Gupta} equals
$4b$. His gradient is taken in the same metric and his Dirichlet form has no factor $\frac12$, so
his gap $\lambda_1$ equals $2\gap(b,\Lambda)$ on $\Lambda(L,L)$. This conversion is ours.

\subsection{Axial gauge and plaquette variables}\label{sec:axial}

Columns are indexed by $x=0,\dots,L_x-1$ and rows by $h=1,\dots,L_y$. The plaquette $(x,h)$ has the
corners $(x,h-1)$, $(x+1,h-1)$, $(x+1,h)$, $(x,h)$. We write $H(x,h)$ for the horizontal link from
$(x,h)$ to $(x+1,h)$, $0\le h\le L_y$, and $V(x,h)$ for the vertical link from $(x,h-1)$ to $(x,h)$,
$0\le x\le L_x$, $1\le h\le L_y$.

The vertical links and the bottom row $H(\cdot,0)$ form a spanning tree $T$. Every configuration is
gauge equivalent to one that equals $1$ on $T$. In that gauge let $Y(x,h)$ be the variable of
$H(x,h)$, so that $Y(x,0)=1$, and put
\begin{equation}\label{eq:X}
  X(x,h)=Y(x,h-1)\,Y(x,h)^{-1}\quad(1\le h\le L_y),\qquad
  Y(x,h)=\bigl(X(x,1)\cdots X(x,h)\bigr)^{-1}.
\end{equation}
The second formula follows from the first. $X(x,h)$ is the holonomy of the plaquette $(x,h)$ in this gauge, and $\tr X(x,h)=\tr U_p$. A
gauge-invariant $F$ is a function of the $Y$, hence of the $X$; we write $F=\Phi(X)$.

\begin{lemma}[independent plaquettes]\label{lem:indep}
Under $\mu$ the variables $X(x,h)$ are independent, each with the law
$\nu_b(dX)\propto\exp(2b\tr X)\,dX$.
\end{lemma}

\begin{proof}
Let $g=g(U)$ be the gauge transformation that equals $1$ at the site $(0,0)$ and makes $U$ equal to
$1$ on $T$; it depends on the tree variables only. For fixed tree variables, each $Y(x,h)$ is a
two-sided translate of the corresponding link variable. So the map from $U$ to the pair (tree
variables, $Y$) preserves product Haar measure. The density of $\mu$ is gauge invariant, hence a
function of $Y$ alone, and equal to the product over plaquettes of $\exp(2b\tr X(x,h))$. In each
column the map $(Y(x,1),\dots,Y(x,L_y))\mapsto(X(x,1),\dots,X(x,L_y))$ is a bijection built from
successive inversions and translations, so it preserves product Haar measure.
\end{proof}

The law $\nu_b$ is invariant under conjugation and under inversion. Lemma~\ref{lem:indep} is
classical; we include the proof to fix the variables.

\subsection{Link rotations}\label{sec:rotations}

Start from a configuration in the axial gauge, rotate one link, $U_e\mapsto e^{s\eta}U_e$, and return to the axial gauge. Because $F$ is gauge
invariant, the derivative of $F$ at $s=0$ is $\langle\eta,\nabla_eF\rangle$, and it equals the
derivative of $\Phi$ along the induced motion of $X$.

\begin{lemma}[motion of the plaquette variables]\label{lem:moves}
Let $\eta,\tau\in\su$ be fixed.
\begin{itemize}[leftmargin=2.8em]
\item[\textup{(H)}] Rotating $H(x,h)$ by $\eta$, for $1\le h\le L_y$:
$X(x,h)\mapsto X(x,h)\,e^{-s\eta}$ and, if $h<L_y$, $X(x,h+1)\mapsto e^{s\eta}X(x,h+1)$.
\item[\textup{(V)}] Rotating $V(x,h)$ by $\tau$: $X(x,h)\mapsto X(x,h)\,e^{-s\tau}$;
$X(x-1,h)\mapsto X(x-1,h)\,e^{s\Ad(Y(x-1,h))\tau}$; and
$X(x,h')\mapsto e^{s\tau}X(x,h')\,e^{-s\tau}$ for every $h'>h$.
\end{itemize}
No other plaquette variable moves. Statements about columns outside $0,\dots,L_x-1$ are void.
\end{lemma}

\begin{proof}
(H) is read off \eqref{eq:X}, since $Y(x,h)\mapsto e^{s\eta}Y(x,h)$. For (V), the rotated link has
the variable $e^{s\tau}$. The gauge transformation equal to $e^{s\tau}$ at the sites $(x,h')$,
$h'\ge h$, and to $1$ elsewhere restores the gauge. It maps $Y(x,h')\mapsto e^{s\tau}Y(x,h')$ and
$Y(x-1,h')\mapsto Y(x-1,h')\,e^{-s\tau}$ for $h'\ge h$, and fixes every other $Y$. Inserting this in
\eqref{eq:X} gives the three rules; in column $x-1$ the two factors cancel for $h'>h$.
\end{proof}

A \emph{flow} $J$ assigns to each link $e$ outside the bottom row a vector $J(e)\in\su$, which may
depend on the configuration. Its derivative is
\begin{equation}\label{eq:DJ}
  D_JF=\sum_e\langle J(e),\nabla_eF\rangle ,\qquad |D_JF|\le\sum_e|J(e)|\,|\nabla_eF| .
\end{equation}
By Lemma~\ref{lem:moves}, $D_JF$ is the derivative of $\Phi$ along the sum of the first-order motions
that the rotations $J(e)$ induce on the $X$. Right and left multiplications of one plaquette variable
add up as vectors in $\su$ after transport by $\Ad$. In \eqref{eq:DJ} the gradient $\nabla_eF$ is taken at the axial-gauge representative of the configuration, where the vectors $J(e)$ are defined. Its length does not depend on the representative.

\subsection{Monotonicity in the volume}

\begin{lemma}[monotonicity]\label{lem:mono}
If $\Lambda_0\subset\Lambda$ are rectangles, then $\gap(b,\Lambda_0)\ge\gap(b,\Lambda)$.
\end{lemma}

\begin{proof}
The restriction of $\mu_{b,\Lambda}$ to the links of $\Lambda_0$ is $\mu_{b,\Lambda_0}$. To see
this, remove the plaquettes of $\Lambda$ outside $\Lambda_0$ one at a time, each time one with a link that belongs to no other remaining plaquette: whole rows from the top, then from the bottom, then columns from the sides. Integrating that link gives a constant, by invariance
of Haar measure.

Let $F$ be gauge invariant on $\Lambda_0$ and put $F'(U)=F(U|_{E(\Lambda_0)})$. Then $F'$ is gauge
invariant on $\Lambda$, it has the same variance as $F$, and $\nabla_eF'$ vanishes for
$e\notin E(\Lambda_0)$. So the Rayleigh quotient of $F'$ on $\Lambda$ equals that of $F$ on
$\Lambda_0$, and it is at least $\gap(b,\Lambda)$.
\end{proof}

\subsection{Statements}

Let $I_n$ be the modified Bessel functions, and let $\gamma_1(b)$ be the Poincar\'e constant of the
one-plaquette law $\nu_b$ (Lemma~\ref{lem:oneplaq}).

\begin{mainthm}[gap for every block size]\label{thm:A}
For every $b\ge 0$, every rectangle $\Lambda$ and every integer $r\ge 2$,
\[
  \gap(b,\Lambda)\ \ge\ \frac27\,\frac{\bigl(1-\sqrt{\kappa_r(b)}\bigr)^2}{r^2}\,\gamma_1(b),
  \qquad \kappa_r(b)=\frac{1+a(b)^{r(r-1)}}{2},\qquad a(b)=\frac{I_3(4b)}{I_1(4b)} .
\]
For $b=0$ the quotient is read as its limit, $a(0)=0$.
\end{mainthm}

\begin{maincor}[uniform gap]\label{cor:B}
For every $b\ge 0$ and all $L_x,L_y\ge 1$,
\[
  \gap\bigl(b,\Lambda(L_x,L_y)\bigr)\ \ge\ 1.9\times10^{-4}.
\]
For $b\le 1$ the bound is $1.5\times10^{-3}$.
\end{maincor}

The proofs are in Section~\ref{sec:proofs}. Corollary~\ref{cor:B} follows from Theorem~\ref{thm:A}
with $r=2$ for $b\le1$ and $r=\lceil\sqrt b\,\rceil+1$ for $b\ge1$, from
$\gamma_1(b)\ge\max\{3/8,\,b/2-3/32\}$ (Lemma~\ref{lem:oneplaq}) and from
$a(b)\le 1-2/(1+\sqrt{1+4b^2})$ (Lemma~\ref{lem:adjoint}).

\section{One plaquette}\label{sec:oneplaq}

Two facts about the one-plaquette law $\nu_b$ enter the proof: a Poincar\'e constant that grows
linearly in $b$, and the mean of the adjoint representation.

\subsection{Poincar\'e inequality}

\begin{lemma}[one plaquette; \post{my04vkoy-75k4cg}]\label{lem:oneplaq}
Let $\gamma_1(b)$ be the largest constant such that, for all smooth $f$ on $\SU(2)$,
\[
  \Var_{\nu_b}(f)\le\frac{1}{\gamma_1(b)}\int\tfrac12|\nabla f|^2\,d\nu_b .
\]
Then $\gamma_1(b)\ge\max\{3/8,\ b/2-3/32\}$ for every $b\ge 0$.
\end{lemma}

\begin{proof}
Let $\rho\in[0,2\pi]$ be the distance from the identity, $\theta=\rho/2$,
$x=\cos\theta=\frac12\tr X$, and $\omega\in S^2$ the direction. The metric is
$d\rho^2+4\sin^2\theta\,d\omega^2$. The law $\nu_b$ has density proportional to
$w(\rho)=\sin^2\theta\,e^{4bx}$ in $\rho$ and is uniform in $\omega$.

The form commutes with conjugation, so it splits over spherical harmonics of degree $l$ in $\omega$.
On $f=F(\rho)Y_l(\omega)$ it equals
\[
  Q_l(F)=\int_0^{2\pi}\Bigl[\tfrac12F'^2+\frac{l(l+1)}{8\sin^2\theta}F^2\Bigr]w\,d\rho .
\]
Put $L=-\frac12\frac{d^2}{d\rho^2}-\frac12\frac{w'}{w}\frac{d}{d\rho}$ and
$L_1=L+1/(4\sin^2\theta)$. The spectrum is discrete. Since $Q_l\ge Q_1$ for $l\ge 1$, $\gamma_1$ is
the smaller of the first non-zero eigenvalue of $L$ (sector $l=0$) and the lowest eigenvalue of
$L_1$ (sector $l=1$).

\emph{Barta's identity.} For $g>0$ on $(0,2\pi)$ and $F=g\varphi$,
\[
  Q_1(F)=\int\tfrac12g^2\varphi'^2\,w\,d\rho+\int F^2\,\frac{L_1g}{g}\,w\,d\rho
  +\Bigl[\tfrac12\varphi^2gg'w\Bigr]_0^{2\pi}.
\]
The identity is applied on $[\epsilon,2\pi-\epsilon]$, and then $\epsilon\to 0$. When the boundary
term vanishes in the limit, $Q_1(F)\ge\inf(L_1g/g)\int F^2w\,d\rho$. The same holds for $L_1+V$
with any bounded function $V$.

\emph{Two families of trial functions.} A direct computation gives, for constants $c$ and $m$,
\begin{align}
  \frac{L_1g}{g}&=\frac38+\Bigl(\frac b2-\frac{5c}{8}\Bigr)x+\Bigl(\frac{bc}{2}-\frac{c^2}{8}\Bigr)(1-x^2)
  &&\text{for } g=\sin\theta\,e^{-cx},\label{eq:trial1}\\
  \frac{L_1g}{g}&=\frac38-\frac{m+m^2+(4m-m^2)x}{8(1+x)}+\frac b2\,x+\frac{bm}{2}(1-x)
  &&\text{for } g=\sin\theta\,(1+x)^{-m}.\label{eq:trial2}
\end{align}

\emph{Sector $l=1$.} An eigenfunction $F$ is $O(\mathrm{dist})$ at both poles. With $c=4b/5$,
\eqref{eq:trial1} gives $L_1g/g=3/8+(8b^2/25)(1-x^2)\ge 3/8$. With $m=1$, \eqref{eq:trial2} gives
$L_1g/g=b/2+1/(8(1+x))\ge b/2+1/16$. In the second case $g$ grows like $1/\delta$ at the far pole,
$\delta=2\pi-\rho$; then $\varphi=O(\delta^2)$ and the boundary term is $O(\delta^3)$. So the lowest
eigenvalue of this sector is at least $\max\{3/8,\ b/2+1/16\}$.

\emph{Sector $l=0$.} Let $Lf=\lambda f$ with $f$ a non-constant function of $\rho$, and put $G=f'$.
Differentiating the equation gives $\bigl(L-\frac12(\log w)''\bigr)G=\lambda G$, and
$-\frac12(\log w)''=1/(4\sin^2\theta)+(b/2)x$. So $G$ is an eigenfunction of $L_1+(b/2)x$ with
eigenvalue $\lambda$, and $G$ is $O(\mathrm{dist})$ at both poles. Adding $(b/2)x$ to
\eqref{eq:trial1} and \eqref{eq:trial2}: $c=8b/5$ gives $3/8+(12b^2/25)(1-x^2)\ge 3/8$, and $m=3/2$
gives $3b/4+(b/4)x-3/32\ge b/2-3/32$. For $m=3/2$, $g$ grows like $\delta^{-2}$,
$\varphi=O(\delta^3)$ and the boundary term is $O(\delta^3)$. So
$\lambda\ge\max\{3/8,\ b/2-3/32\}$.
\end{proof}

At $b=0$ the bound $3/8$ is attained.

\subsection{Mean of the adjoint representation}

\begin{lemma}[adjoint mean]\label{lem:adjoint}
The mean of $\Ad(X)$ under $\nu_b$ is $a(b)$ times the identity, with
\[
  a(b)=\frac{I_3(4b)}{I_1(4b)}=1-\frac{\E_{\nu_b}[\tr X]}{2b},\qquad
  0\le a(b)\le 1-\frac{2}{1+\sqrt{1+4b^2}}
\]
for $b>0$, and $a(0)=0$.
\end{lemma}

\begin{proof}
The mean commutes with $\Ad(g)$ for all $g$, because $\nu_b$ is conjugation invariant. $\Ad$ is
irreducible, so the mean is a scalar $a$, and $3a=\E[\tr\Ad(X)]=\E[t^2]-1$ with $t=\tr X$. For $b=0$
the law is Haar measure, the character $\tr\Ad$ has mean zero, and $a=0$. Let $b>0$.

Integration by parts against $\nu_b$ gives $\E[\Delta t+2b|\nabla t|^2]=0$. Here
$\Delta t=-\frac34t$ and $|\nabla t|^2=1-t^2/4$. Hence $\E[t^2]=4-\frac{3}{2b}\E[t]$ and
$a=1-\E[t]/(2b)$.

The variable $x=t/2$ has density proportional to $\sqrt{1-x^2}\,e^{4bx}$ on $[-1,1]$. Hence
$\E[t]=2I_2(4b)/I_1(4b)$, and the recurrence $I_1(z)-I_3(z)=(4/z)I_2(z)$ gives
$a=I_3(4b)/I_1(4b)$.

For the bound let $R(z)=I_2(z)/I_1(z)$ and $s(z)=z/(2+\sqrt{4+z^2})$. The Bessel recurrences give
$R'=1-R^2-3R/z$. The function $s$ satisfies $s^2+4s/z=1$ and $s'=2s/(z\sqrt{4+z^2})<s/z$. Near zero,
$R=z/4-z^3/96+\cdots$ exceeds $s=z/4-z^3/64+\cdots$. At a first point with $R=s$ one would have
$R'=1-s^2-3s/z=s/z>s'$, which is impossible. So $R\ge s$, and $a=1-(4/z)R(z)$ at $z=4b$ gives the
bound.
\end{proof}

\section{The flow}\label{sec:flow}

\subsection{Martingale decomposition}\label{sec:martingale}

Order the plaquettes row by row from the bottom, and from left to right within a row. Let $\fF_p$ be
the $\sigma$-algebra generated by the $X_q$ with $q\le p$, and $M_p=\E[\Phi\mid\fF_p]$. Then $M_p$ is
a function of the $X_q$, $q\le p$. Write $\nabla_pM_p$ for its gradient in the variable $X_p$ with
the others fixed.

\begin{lemma}[martingale decomposition]\label{lem:martingale}
\[
  \Var(F)\le\frac{1}{\gamma_1(b)}\sum_{p}\E\bigl[\tfrac12|\nabla_pM_p|^2\bigr].
\]
\end{lemma}

\begin{proof}
Martingale differences are orthogonal, so $\Var(F)=\sum_p\E[(M_p-M_{p'})^2]$, where $p'$ is the
predecessor of $p$ and $M$ for the empty set is $\E[F]$. By Lemma~\ref{lem:indep}, $M_{p'}$ is the
average of $M_p$ over $X_p$ with law $\nu_b$. The conditional expectation of $(M_p-M_{p'})^2$ given
$\fF_{p'}$ is therefore the variance of $M_p$ in the variable $X_p$, and Lemma~\ref{lem:oneplaq}
bounds it.
\end{proof}

For $\xi\in\su$ let $R_\xi M_p$ be the derivative of $M_p$ along $X_p\mapsto X_pe^{s\xi}$, the other
variables fixed. The metric is bi-invariant, so $|\nabla_pM_p|$ is the supremum of $R_\xi M_p$
over unit vectors $\xi$. The maximising $\xi$ can be chosen as a measurable function of the $X_q$,
$q\le p$. For such $\xi$,
\begin{equation}\label{eq:RM}
  R_\xi M_p=\E\bigl[R_\xi\Phi\mid\fF_p\bigr],
\end{equation}
because the variables after $p$ are integrated against a fixed product measure and $\xi$ is frozen
in the derivative.

\subsection{Construction}\label{sec:construction}

Fix $p=(x,y)$, an integer $r\ge 2$ with $x+r\le L_x-1$, and a unit vector $\xi\in\su$ that is
$\fF_p$-measurable. The flow $J=J_{p,\xi}$ is built in stages $j=0,1,\dots$. Stage $j$ starts at the
height $h=y+jr$ with a vector $\eta=\eta_j$ placed on $H(x,h)$, and $\eta_0=\xi$. If $h=L_y$ the
construction ends. If $h+r\le L_y$ the stage consists of five steps (Figure~\ref{fig:flow}).
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{Straight route.} Place $\alpha_k$ on $H(x,k)$ for $h<k<h+r$, where
$\alpha_{h+1}=\frac12\Ad\bigl(X(x,h+1)^{-1}\bigr)\eta$ and
$\alpha_k=\Ad\bigl(X(x,k)^{-1}\bigr)\alpha_{k-1}$.
\item \emph{Detour, outward.} Place $\tau_i$ on $V(x+i,h+1)$ for $i=1,\dots,r$, where
$\tau_1=-\frac12\Ad\bigl(Y(x,h)^{-1}\bigr)\eta$ and
$\tau_{i+1}=\Ad\bigl(Y(x+i,h+1)^{-1}\bigr)\tau_i$.
\item \emph{Detour, upward.} Place $\beta_k$ on $H(x+r,k)$ for $h<k<h+r$, where
$\beta_{h+1}=-\tau_r$ and $\beta_k=\Ad\bigl(X(x+r,k)^{-1}\bigr)\beta_{k-1}$.
\item \emph{Detour, return.} Place $\sigma_i$ on $V(x+i,h+r)$ for $i=r,\dots,1$, where
$\sigma_r=\Ad\bigl(X(x+r,h+r)^{-1}\bigr)\beta_{h+r-1}$ and
$\sigma_i=\Ad\bigl(Y(x+i,h+r)\bigr)\sigma_{i+1}$.
\item \emph{Merge.} Place
$\eta_{j+1}=\Ad\bigl(X(x,h+r)^{-1}\bigr)\alpha_{h+r-1}+\Ad\bigl(Y(x,h+r)\bigr)\sigma_1$ on
$H(x,h+r)$. This starts stage $j+1$.
\end{enumerate}
If $h<L_y<h+r$ the stage is truncated: steps 1 to 3 are carried out with $k$ running up to $L_y$,
and the construction ends. Both routes then leave through the free top. All transports are
isometries, so every vector of stage $j$ has length $|\eta_j|/2$, except $\eta_j$ itself.

\begin{figure}[t]
\centering
\includegraphics[scale=1.2]{figures/flow.pdf}
\caption{One full stage of the flow for $r=3$. Thick segments are the rotated links. The vector
$\eta$ enters on $H(x,h)$. Half of the vector goes straight up column $x$ (solid), half around the
shaded block of $r(r-1)$ plaquettes (dashed). The two halves recombine on $H(x,h+r)$ as
$\eta'=\eta_{j+1}$, with a relative rotation by $\Ad(W)$. Plaquettes above a rotated vertical link, in the column to its right, are conjugated.}\label{fig:flow}
\end{figure}

\subsection{What the flow does}

\begin{proposition}[motion under the flow]\label{prop:motion}
Under the flow $J$, to first order:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item $X_p\mapsto X_pe^{-s\xi}$;
\item each plaquette $q=(x',h')$ in a row above $y$ is conjugated,
$X_q\mapsto e^{s\zeta_q}X_qe^{-s\zeta_q}$, where $\zeta_q$ is the sum of the vectors placed on the
vertical links $V(x',k)$ with $k<h'$;
\item no other plaquette variable moves; in particular none with $q<p$ moves.
\end{enumerate}
Moreover $\zeta_q$ is a function of $\xi$ and of the variables $X$ in rows strictly below the row of
$q$. It does not depend on $X_q$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:moves} to each rotated link of a full stage with entering height $h$ and
vector $\eta$. Table~\ref{tab:motion} lists the motions of each plaquette.

In the second row of the table the three vectors, transported to the right of $X(x,h+1)$, are
$\Ad(X(x,h+1)^{-1})\eta$, $-\alpha_{h+1}$ and $\Ad(Y(x,h+1))\tau_1$. They sum to zero because
$X(x,h+1)^{-1}=Y(x,h+1)Y(x,h)^{-1}$. The other cancellations are the recursions of
Section~\ref{sec:construction}. A truncated stage has the same table with the rows that involve the
height $h+r$ removed.

The rotated links lie in columns $x,\dots,x+r$ at heights at least $y$, and by Lemma~\ref{lem:moves}
they move plaquettes of these columns only. This proves (i) to (iii).

For the last claim, by induction over the stages: $\eta_j$ is a function of $\xi$ and of rows
$\le h$; $\alpha_k$ and $\beta_k$ of rows $\le k$; $\tau_i$ of rows $\le h+1$; $\sigma_i$ and
$\eta_{j+1}$ of rows $\le h+r$. A plaquette in row $h'$ is conjugated by the $\tau_i$ of stages with
$h+1<h'$ and by the $\sigma_i$ of stages with $h+r<h'$.
\end{proof}

\begin{table}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.27\textwidth}Yp{0.2\textwidth}@{}}
\toprule
Plaquette & Rotations acting on it & Net effect\\
\midrule
$(x,h)$ & right factor $e^{-s\eta}$ from $H(x,h)$ &
  $j=0$: this is (i); $j\ge1$: cancelled by the merge of stage $j-1$\\\addlinespace
$(x,h+1)$ & left factor $e^{s\eta}$ from $H(x,h)$; right factors $e^{-s\alpha_{h+1}}$ from
  $H(x,h+1)$ and $e^{s\Ad(Y(x,h+1))\tau_1}$ from $V(x+1,h+1)$ & none\\\addlinespace
$(x,k)$, $h+1<k<h+r$ & $e^{s\alpha_{k-1}}$ on the left, $e^{-s\alpha_k}$ on the right & none\\\addlinespace
$(x,h+r)$ & $e^{s\alpha_{h+r-1}}$ on the left; $e^{s\Ad(Y(x,h+r))\sigma_1}$ and
  $e^{-s\eta_{j+1}}$ on the right & none\\\addlinespace
$(x+i,h+1)$, $1\le i<r$ & right factors $e^{-s\tau_i}$ and $e^{s\Ad(Y(x+i,h+1))\tau_{i+1}}$ & none\\\addlinespace
$(x+r,h+1)$ & right factors $e^{-s\tau_r}$ and $e^{-s\beta_{h+1}}$ & none\\\addlinespace
$(x+r,k)$, $h+1<k<h+r$ & $e^{s\beta_{k-1}}$ on the left, $e^{-s\beta_k}$ on the right;
  conjugation by $\tau_r$ & conjugation by $\tau_r$\\\addlinespace
$(x+r,h+r)$ & $e^{s\beta_{h+r-1}}$ on the left, $e^{-s\sigma_r}$ on the right; conjugation by
  $\tau_r$ & conjugation by $\tau_r$\\\addlinespace
$(x+i,h+r)$, $1\le i<r$ & right factors $e^{-s\sigma_i}$ and $e^{s\Ad(Y(x+i,h+r))\sigma_{i+1}}$;
  conjugation by $\tau_i$ & conjugation by $\tau_i$\\\addlinespace
$(x+i,k)$, $1\le i<r$, $h+1<k<h+r$ & conjugation by $\tau_i$ & conjugation by $\tau_i$\\\addlinespace
$(x+i,k)$, $1\le i\le r$, $k>h+r$ & conjugation by $\tau_i$ and by $\sigma_i$ &
  conjugation by $\tau_i+\sigma_i$\\
\bottomrule
\end{tabularx}
\caption{Motion of the plaquette variables in one full stage of the flow
(proof of Proposition~\ref{prop:motion}).}\label{tab:motion}
\end{table}

\subsection{Transport identity}

\begin{proposition}[transport identity]\label{prop:transport}
With $D_JF$ as in \eqref{eq:DJ},
\[
  R_\xi M_p=-\,\E\bigl[D_JF\mid\fF_p\bigr],\qquad\text{hence}\qquad
  |R_\xi M_p|\le\sum_e\E\bigl[\,|J(e)|\,|\nabla_eF|\;\big|\;\fF_p\bigr].
\]
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:motion}, $D_JF=-R_\xi\Phi+\sum_qC_q$, where $C_q$ is the derivative of
$\Phi$ along the conjugation of $X_q$ by $\zeta_q$, and $q$ runs over the rows above $y$.

Fix such a $q$ and condition on all $X$ with index other than $q$. Then $\zeta_q$ is fixed and $X_q$
has the law $\nu_b$. The conditional mean of $C_q$ is the derivative at $s=0$ of the integral of
$\Phi(\dots,e^{s\zeta_q}X_qe^{-s\zeta_q},\dots)$ against $\nu_b$. It vanishes because $\nu_b$ is
conjugation invariant. Since $q>p$, this conditioning contains $\fF_p$, so $\E[C_q\mid\fF_p]=0$. The
identity follows with \eqref{eq:RM}.
\end{proof}

\section{Decay of the flow}\label{sec:decay}

The second moment of the vector that enters stage $j$ is $\kappa_r^{\,j}$. This is the only place
where the group must be non-abelian.

\begin{proposition}[decay]\label{prop:decay}
For every full stage, $\E[|\eta_{j+1}|^2\mid\fF_p]=\kappa_r\,\E[|\eta_j|^2\mid\fF_p]$. Hence
$\E[|\eta_j|^2\mid\fF_p]=\kappa_r^{\,j}$ for all $j$ that occur.
\end{proposition}

\begin{proof}
Consider a full stage with entering height $h$ and vector $\eta$. The recursion of step 1 and
\eqref{eq:X} give
\[
  \Ad\bigl(X(x,h+r)^{-1}\bigr)\alpha_{h+r-1}=\tfrac12\Ad\bigl(Y(x,h+r)\,Y(x,h)^{-1}\bigr)\eta .
\]
The recursions of steps 2 to 4 give
\begin{gather*}
  \Ad\bigl(Y(x,h+r)\bigr)\sigma_1=\tfrac12\Ad\bigl(Y(x,h+r)\bigr)\Ad(W)\Ad\bigl(Y(x,h)^{-1}\bigr)\eta ,\\
  W=\bigl[Y(x+1,h+r)\cdots Y(x+r,h+r)\bigr]\,\bigl[Y(x+1,h+1)\cdots Y(x+r,h+1)\bigr]^{-1}.
\end{gather*}
$W$ is the holonomy around the block of $r(r-1)$ plaquettes in columns $x+1,\dots,x+r$ and rows
$h+2,\dots,h+r$. With the unit vector $u=\Ad(Y(x,h)^{-1})\eta/|\eta|$, the merge of step 5 gives
\[
  |\eta_{j+1}|^2=\tfrac14|\eta_j|^2\,\bigl|(1+\Ad(W))u\bigr|^2
  =\tfrac12|\eta_j|^2\bigl(1+\langle u,\Ad(W)u\rangle\bigr).
\]
Put $Z_i=Y(x+i,h+1)$ and $P_i=X(x+i,h+2)\cdots X(x+i,h+r)$, so that $Y(x+i,h+r)=P_i^{-1}Z_i$. Then
\[
  W=P_1^{-1}\cdot\bigl(Z_1P_2^{-1}Z_1^{-1}\bigr)\cdot\bigl(Z_1Z_2P_3^{-1}Z_2^{-1}Z_1^{-1}\bigr)\cdots
  \bigl(Z_1\cdots Z_{r-1}P_r^{-1}Z_{r-1}^{-1}\cdots Z_1^{-1}\bigr).
\]
Let $\fG$ be generated by $\fF_p$ and by all $X$ in rows $\le h+1$. The $Z_i$, the vector $u$ and
$|\eta_j|$ are $\fG$-measurable (Proposition~\ref{prop:motion}). The $P_i$ are products of $r-1$
plaquette variables each, from rows $h+2,\dots,h+r$. These rows lie above row $y+1$, so the $P_i$
are independent of $\fG$ and of each other.

By Lemma~\ref{lem:adjoint} and the invariance of $\nu_b$ under inversion, the mean of
$\Ad(P_i^{-1})$ is $a(b)^{r-1}$ times the identity. Scalars commute with the conjugations by the
$Z_i$, so $\E[\Ad(W)\mid\fG]=a(b)^{r(r-1)}$ times the identity. Therefore
\[
  \E\bigl[|\eta_{j+1}|^2\mid\fG\bigr]=\tfrac12\bigl(1+a(b)^{r(r-1)}\bigr)|\eta_j|^2=\kappa_r\,|\eta_j|^2 ,
\]
and the claim follows by conditioning on $\fF_p\subset\fG$.
\end{proof}

\begin{corollary}\label{cor:A}
Let $A_p(e)^2=\E[|J(e)|^2\mid\fF_p]$. Then $A_p(e)=\kappa_r^{\,j/2}$ on the link $H(x,y+jr)$,
$A_p(e)=\frac12\kappa_r^{\,j/2}$ on every other link of stage $j$, and $A_p(e)=0$ on all remaining
links. These numbers are deterministic.
\end{corollary}

For $\U(1)$ the adjoint action is trivial, $W$ acts as the identity and $\kappa=1$: the flow does
not decay.

\section{Proof of the theorems}\label{sec:proofs}

By Lemma~\ref{lem:mono} it is enough to prove Theorem~\ref{thm:A} for $L_x\ge 2r$. We write $K=1/(1-\sqrt{\kappa_r})$.

\subsection{Plaquettes near the right edge}

For $p=(x,y)$ with $x+r>L_x-1$ the detour of Section~\ref{sec:construction} does not fit. Then
$x\ge r$, and we use the mirror image of the construction, with the detour through the columns $x-1,\dots,x-r$. It rotates the links $H(x,k)$ and $H(x-r,k)$ and the vertical links $V(x-i+1,h+1)$ and $V(x-i+1,h+r)$, $i=1,\dots,r$.

\begin{lemma}[mirrored flow]\label{lem:mirror}
Propositions~\ref{prop:motion}, \ref{prop:transport} and~\ref{prop:decay} and
Corollary~\ref{cor:A} hold for the mirrored flow.
\end{lemma}

\begin{proof}
Reflect the lattice in a vertical line. Reflection keeps the direction of the vertical links and reverses the horizontal ones, so each horizontal link variable is replaced by its inverse. The axial-gauge variables of the reflected lattice are, in
column $x$ and row $h$,
\[
  \tilde X(x,h)=Y(x,h-1)^{-1}\,Y(x,h)=Y(x,h-1)^{-1}\,X(x,h)^{-1}\,Y(x,h-1).
\]
Four facts carry the argument over.
\begin{itemize}
\item The reflected variables are independent with law $\nu_b$, by Lemma~\ref{lem:indep} on the
reflected lattice.
\item In each column, the reflected variables of rows $\le h$ generate the same $\sigma$-algebra as
the original ones. The $\sigma$-algebra $\fF_p$ is generated by complete lower parts of columns, so
it is generated by the corresponding reflected variables, and the others are independent of it.
\item With the other variables of $\fF_p$ fixed, the map from $X_p$ to $\tilde X_p$ is an isometry
of $\SU(2)$: an inversion followed by conjugation with the fixed element $Y(x,y-1)$. So $|\nabla_pM_p|$ is the same in either variable.
\item A rotation of an inverted link variable by $\eta$ is a rotation of the original variable $U$
by $-\Ad(U)\eta$. So the gradient in a reversed link is the image of the original gradient under an
isometry, and $|\nabla_eF|$ and the Dirichlet form are the same in both lattices.
\end{itemize}
Sections~\ref{sec:flow} and~\ref{sec:decay} used Lemma~\ref{lem:moves}, these four facts, and the positions of the moved plaquettes (rows above $y$) and of the block (rows $\ge y+2$). All of them
hold in the reflected lattice.
\end{proof}

\subsection{The Schur test}

Choose $\xi$ as the unit vector with $R_\xi M_p=|\nabla_pM_p|$, and let
$B_p(e)^2=\E[|\nabla_eF|^2\mid\fF_p]$. Proposition~\ref{prop:transport} and the Cauchy--Schwarz
inequality under the conditional expectation give $|\nabla_pM_p|\le\sum_eA_p(e)B_p(e)$. For positive
weights $c_e$,
\[
  \Bigl(\sum_eA_p(e)B_p(e)\Bigr)^2\le\Bigl(\sum_eA_p(e)\,c_e\Bigr)
  \Bigl(\sum_e\frac{A_p(e)}{c_e}B_p(e)^2\Bigr).
\]
Taking expectations, summing over $p$ and using $\E[B_p(e)^2]=\E|\nabla_eF|^2$,
\begin{equation}\label{eq:schur}
  \sum_p\E|\nabla_pM_p|^2\le\max_p\Bigl(\sum_eA_p(e)\,c_e\Bigr)\cdot
  \max_e\Bigl(\frac{1}{c_e}\sum_pA_p(e)\Bigr)\cdot\sum_e\E|\nabla_eF|^2 .
\end{equation}

\subsection{Counting}

The sums are evaluated with Corollary~\ref{cor:A}; Table~\ref{tab:count} lists them. Take
$c_e=C_H$ on horizontal links and $c_e=C_V$ on vertical links. Then the second maximum in
\eqref{eq:schur} is at most $1$, and the first is at most $rK\,(C_H+C_V)\le\frac72r^2K^2$. Hence
\begin{equation}\label{eq:count}
  \sum_p\E|\nabla_pM_p|^2\le\frac72\,r^2K^2\sum_e\E|\nabla_eF|^2=7\,r^2K^2\,\cE_\Lambda(F).
\end{equation}

\begin{table}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}Y>{\raggedright\arraybackslash}p{0.2\textwidth}@{}}
\toprule
Sum & Contributions & Bound\\
\midrule
Fixed $p$, horizontal links & per stage: one link with weight $1$ and $2(r-1)$ links with weight
  $\frac12$, times $\kappa_r^{\,j/2}$ & $rK$\\\addlinespace
Fixed $p$, vertical links & per stage: $2r$ links with weight $\frac12$, times
  $\kappa_r^{\,j/2}$ & $rK$\\\addlinespace
Fixed horizontal link $H(x',k)$, over $p$ & sources in column $x'$: per $j$, one with weight $1$
  and at most $r-1$ with weight $\frac12$; sources in columns $x'-r$ and $x'+r$: per $j$, at most
  $r-1$ each with weight $\frac12$ & \mbox{$C_H=\frac12(3r-1)K$}\\\addlinespace
Fixed vertical link $V(x',k)$, over $p$ & sources in the $r$ columns to the left (right detours)
  and in $r$ columns to the right (mirrored detours): per column and per $j$, at most two with
  weight $\frac12$ & $C_V=2rK$\\
\bottomrule
\end{tabularx}
\caption{Row and column sums of the numbers $A_p(e)$ of Corollary~\ref{cor:A}; weights are
multiplied by $\kappa_r^{\,j/2}$ and summed over the stages $j$.}\label{tab:count}
\end{table}

\subsection{Proof of Theorem~\ref{thm:A}}

Lemma~\ref{lem:martingale} and \eqref{eq:count} give
$\Var(F)\le\frac{7r^2K^2}{2\gamma_1(b)}\,\cE_\Lambda(F)$ for every gauge-invariant $F$, when
$L_x\ge 2r$. This is the bound of Theorem~\ref{thm:A}. Lemma~\ref{lem:mono} extends it to all
rectangles. \qed

\subsection{Proof of Corollary~\ref{cor:B}}

\emph{Case $b\le 1$, $r=2$.} By Lemma~\ref{lem:adjoint}, $a(b)\le 1-2/(1+\sqrt5)<0.382$. Then
$\kappa_2<(1+0.382^2)/2<0.573$ and $(1-\sqrt{\kappa_2})^2>0.059$. With $\gamma_1\ge 3/8$,
Theorem~\ref{thm:A} gives $\gap\ge\frac27\cdot0.059\cdot\frac38\cdot\frac14>1.5\times10^{-3}$.

\emph{Case $b\ge 1$, $r=\lceil\sqrt b\,\rceil+1$.} Then $r(r-1)\ge b$ and $r\le 3\sqrt b$. By
Lemma~\ref{lem:adjoint},
\[
  a(b)^{r(r-1)}\le a(b)^b\le\exp\Bigl(-\frac{2b}{1+\sqrt{1+4b^2}}\Bigr)
  \le\exp\Bigl(-\frac{2}{1+\sqrt5}\Bigr)<0.54 ,
\]
because $2b/(1+\sqrt{1+4b^2})$ increases with $b$. So $\kappa_r<0.77$ and
$(1-\sqrt{\kappa_r})^2>0.0149$. With $\gamma_1(b)\ge b/2-3/32\ge 13b/32$ and $r^2\le 9b$,
Theorem~\ref{thm:A} gives $\gap\ge\frac27\cdot0.0149\cdot\frac{13}{32}\cdot\frac19>1.9\times10^{-4}$.
\qed

\section{Consequences}\label{sec:consequences}

Let $L_{b,\Lambda}$ be the generator of the Langevin dynamics, the self-adjoint operator on
$L^2(\mu_{b,\Lambda})$ with $\langle F,-L_{b,\Lambda}F\rangle=\cE_\Lambda(F)$, and let
$P_t=e^{tL_{b,\Lambda}}$ be its semigroup. Gauge transformations preserve the measure and the form,
so $P_t$ commutes with them and maps gauge-invariant functions to gauge-invariant functions.
Averaging a function over the gauge group, which is compact, does not increase its $L^2$ norm or its
form, and it maps smooth functions to smooth gauge-invariant functions. So the Poincar\'e inequality
of Corollary~\ref{cor:B} extends from smooth gauge-invariant functions to every gauge-invariant
function in the domain of the form. In this section $c_0=1.9\times10^{-4}$.

\subsection{Relaxation}

\begin{maincor}[relaxation]\label{cor:C}
Let $b\ge 0$, let $\Lambda$ be a rectangle, and let $F$ and $G$ be gauge-invariant functions in
$L^2(\mu_{b,\Lambda})$. Let $(U_t)_{t\ge0}$ be the stationary Langevin dynamics. Then
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item $\Var(P_tF)\le e^{-2c_0t}\,\Var(F)$ for all $t\ge0$;
\item $\bigl|\operatorname{Cov}\bigl(F(U_0),G(U_t)\bigr)\bigr|\le e^{-c_0t}\sqrt{\Var(F)\Var(G)}$ for
all $t\ge0$;
\item $\Var\Bigl(\frac1T\int_0^TF(U_t)\,dt\Bigr)\le\dfrac{2}{c_0T}\,\Var(F)$ for all $T>0$.
\end{enumerate}
\end{maincor}

\begin{proof}
(i) On the closed subspace of gauge-invariant functions with mean zero, which $P_t$ preserves, the
spectrum of $-L_{b,\Lambda}$ lies in $[\gap(b,\Lambda),\infty)$, and $\gap(b,\Lambda)\ge c_0$.
(ii) Put $F_0=F-\E F$ and $G_0=G-\E G$. By stationarity and symmetry,
$\operatorname{Cov}(F(U_0),G(U_t))=\langle F_0,P_tG_0\rangle=\langle P_{t/2}F_0,P_{t/2}G_0\rangle$,
and (i) bounds both factors. (iii) The variance equals
$T^{-2}\int_0^T\!\!\int_0^T\operatorname{Cov}(F(U_s),F(U_t))\,ds\,dt$, which by (ii) is at most
$T^{-2}\Var(F)\int_0^T\!\!\int_0^Te^{-c_0|t-s|}\,ds\,dt\le 2\Var(F)/(c_0T)$.
\end{proof}

Let $\rho_F(t)$ be the autocorrelation of $F$ at lag $t$ in the stationary dynamics, normalised to
$\rho_F(0)=1$. By (ii), the integrated autocorrelation time $\int_0^\infty\rho_F(t)\,dt$ of every
gauge-invariant observable is at most $1/c_0$ in lattice time, for all couplings and all rectangles.
The statement is about the dynamics in continuous time. It says nothing about an algorithm with a
finite time step.

\subsection{Infinite volume}

By the first paragraph of the proof of Lemma~\ref{lem:mono}, which applies to every pair of nested
rectangles in $\mathbb{Z}^2$, the measures $\mu_{b,\Lambda}$ are consistent. So there is one
probability measure $\mu_b$ on the configurations on all links of $\mathbb{Z}^2$ whose restriction to
each rectangle $\Lambda$ is $\mu_{b,\Lambda}$.

\begin{maincor}[infinite volume]\label{cor:D}
Let $b\ge 0$, and let $F$ be a smooth function of finitely many link variables of $\mathbb{Z}^2$ that
is invariant under the gauge transformations of $\mathbb{Z}^2$. Then
\[
  \Var_{\mu_b}(F)\ \le\ \frac{1}{c_0}\cdot\frac12\sum_{e}\int|\nabla_eF|^2\,d\mu_b .
\]
\end{maincor}

\begin{proof}
Choose a rectangle $\Lambda$ that contains the links on which $F$ depends. Every gauge
transformation of $\Lambda$ extends to one of $\mathbb{Z}^2$, so $F$ is a gauge-invariant function
on $\Lambda$. Both sides are computed under $\mu_{b,\Lambda}$, and Corollary~\ref{cor:B} applies.
\end{proof}

\subsection{Continuum scaling}\label{sec:continuum}

We first record a formal dictionary; it is a computation and not a theorem. Let $a$ be a lattice
spacing and write $U_e=\exp(aA_e)$ with $A_e\in\su$. An element $\exp(X)$ with $|X|=\theta$ has trace
$2\cos(\theta/2)$, so $\tr U_p=2-\frac14a^4|F_p|^2$ to leading order, where $a^2F_p$ is the logarithm of
$U_p$. The weight $\exp(2b\sum_p\tr U_p)$ is then, to leading order, $\exp(-\frac12ba^2\int|F|^2)$. This
is the weight of the Yang--Mills action $\frac{1}{2g^2}\int|F_A|^2\,d^2x$ when
\begin{equation}\label{eq:bg}
  b=\frac{1}{g^2a^2}.
\end{equation}
With \eqref{eq:bg} the one-plaquette law $\nu_b$ has variance about $g^2a^2$ in each direction of
$\su$, and a block of $b$ plaquettes has the area $1/g^2$. The form $\cE_\Lambda$ gives each link
variable a Brownian motion of unit speed. For $A_e$ this is the noise $a^{-1}dB_t$, the
discretisation of a space-time white noise $\xi$, and the drift is $-\frac12$ times the $L^2$ gradient
of the action. So the lattice dynamics is formally a discretisation of
\[
  \partial_tA=-\frac{1}{2g^2}\,d_A^*F_A+\xi ,\qquad\text{that is,}\qquad
  \partial_sA=-d_A^*F_A+\sqrt2\,g\,\xi\quad\text{in the time } s=\frac{t}{2g^2}.
\]
In two dimensions $g^2$ is an inverse area and $s$ is an area.

\begin{maincor}[continuum scaling]\label{cor:E}
Fix $g>0$. For $a>0$ and a rectangle $\Lambda$ put $b=1/(g^2a^2)$ and
$\mathcal{L}_a=2g^2L_{b,\Lambda}$. For every $a$ and every rectangle, the spectral gap of
$\mathcal{L}_a$ on gauge-invariant functions is at least $2g^2c_0=3.8\times10^{-4}\,g^2$.
\end{maincor}

This is Corollary~\ref{cor:B} in other units. Its content is the dictionary: $\mathcal{L}_a$ is the
lattice generator in the time $s$, and the bound depends neither on the lattice spacing nor on the
size of the rectangle. Chevyrev and Shen \cite{CS} (not read in full) write the continuum dynamic as
$\partial_tA=-d_A^*F_A+\xi$ with the inner product $-\frac12\operatorname{Tr}XY$ on the Lie algebra,
and their Wilson lattice action in two dimensions is
$\varepsilon^{-2}\operatorname{Re}\operatorname{Tr}(1-U_p)$. By our conversion this is $g^2=2$,
$b=1/(2\varepsilon^2)$, and their time is ours divided by $4$. In that normalisation
Corollary~\ref{cor:B} gives a gap of at least $7.6\times10^{-4}$ for every lattice spacing
$\varepsilon$, on rectangles with free boundary.

\begin{proposition}[passage to a limit]\label{prop:limit}
Fix $g>0$. Let $a_n\to0$, let $\Lambda_n$ be rectangles, $b_n=1/(g^2a_n^2)$, and let $F_n$ be
gauge-invariant functions in $L^2(\mu_{b_n,\Lambda_n})$. Write $\mu_n=\mu_{b_n,\Lambda_n}$ and
$P^{(n)}_s=\exp(s\mathcal{L}_{a_n})$. Suppose that a probability measure $\mu$, a Markov semigroup
$(P_s)$ on $L^2(\mu)$, a function $F\in L^2(\mu)$ and a time $s>0$ satisfy
\[
  \mu_n(F_n)\to\mu(F),\qquad\mu_n(F_n^2)\to\mu(F^2),\qquad
  \langle F_n,P^{(n)}_sF_n\rangle_{\mu_n}\to\langle F,P_sF\rangle_\mu .
\]
Then $\langle F,P_sF\rangle_\mu-\mu(F)^2\le e^{-2g^2c_0s}\,\Var_\mu(F)$.
\end{proposition}

\begin{proof}
By symmetry of $P^{(n)}$ and Corollary~\ref{cor:C}(i) in the time $s$,
$\langle F_n,P^{(n)}_sF_n\rangle_{\mu_n}-\mu_n(F_n)^2=\Var_{\mu_n}\bigl(P^{(n)}_{s/2}F_n\bigr)
\le e^{-2g^2c_0s}\Var_{\mu_n}(F_n)$. Let $n\to\infty$.
\end{proof}

We do not prove a convergence of this kind. On the torus the continuum dynamic is a Markov process
on gauge orbits \cite{CCHS}, the Yang--Mills measure is invariant for it, and lattice dynamics with
Wilson action converge to it \cite{CS} (neither read in full). Our bound is for free boundary, and we
know of no such result there. Proposition~\ref{prop:limit} says what the uniform bound would give:
equilibrium autocorrelations of the limiting dynamics that decay at a rate of order $g^2$.

\section{Log-Sobolev inequalities}\label{sec:lsi}

For a probability measure $m$ and a function $g\ge 0$ put
$\Ent_m(g)=\int g\log g\,dm-\int g\,dm\,\log\int g\,dm$, and write $\Ent$ for $\Ent_\mu$. This
section proves two log-Sobolev inequalities for $\mu=\mu_{b,\Lambda}$ on rectangles with free
boundary. Both are uniform in the volume and explicit in $b$. Neither is uniform in $b$.

\begin{mainthm}[log-Sobolev inequality for gauge-invariant functions]\label{thm:F}
For every $b\ge 0$, all $L_x,L_y\ge 1$ and every smooth gauge-invariant $F$ on
$\Lambda=\Lambda(L_x,L_y)$,
\[
  \Ent\bigl(F^2\bigr)\ \le\ 102\,\min\{L_x,\,L_y,\,1+4b\}\;\cE_\Lambda(F).
\]
\end{mainthm}

\begin{mainthm}[log-Sobolev inequality for all functions]\label{thm:G}
For every $b\ge 0$, every rectangle $\Lambda$ and every smooth function $F$ of the link variables,
gauge invariant or not,
\[
  \Ent\bigl(F^2\bigr)\ \le\ \bigl(102+451\,b+342\,b^2\bigr)\,\cE_\Lambda(F).
\]
\end{mainthm}

Theorem~\ref{thm:F} is \post{my11pli4-4qvn0d} and Theorem~\ref{thm:G} is \post{my12o6ho-eg6vlv}. An
inequality $\Ent(F^2)\le C\,\cE_\Lambda(F)$ applied to $1+tF$ gives, as $t\to0$,
$\Var(F)\le\frac C2\,\cE_\Lambda(F)$. Hence:

\begin{corollary}[gaps]\label{cor:lsigap}
\textup{(i)} For every $b\ge0$ and all $L_x,L_y\ge1$,
\[
  \gap\bigl(b,\Lambda(L_x,L_y)\bigr)\ \ge\ \frac{1}{51\,\min\{L_x,L_y,1+4b\}} .
\]

\textup{(ii)} For every $b\ge0$, every rectangle and every smooth $F$, gauge invariant or not,
$\Var(F)\le\frac12\bigl(102+451b+342b^2\bigr)\,\cE_\Lambda(F)$.
\end{corollary}

Part (i) is better than Corollary~\ref{cor:B} when $\min\{L_x,L_y,1+4b\}\le103$, so for every
$b\le25$, and at every $b$ for rectangles with a side of at most $103$ plaquettes. For $b\le1$ it gives
$\gap\ge1/255$. Part (ii) is the only statement of this paper about the variance of functions that
are not gauge invariant. Its constant grows like $b^2$.

\paragraph{Normalisation.}
Inequality (1.2) of \cite{PS} reads $\Ent(F^2)\le 2C_{N,\beta}\sum_e\int|\nabla_eF|^2d\mu$, with the
gradient taken in the Hilbert--Schmidt metric. For $N=2$ that gradient has $\sqrt2$ times the length
of ours, so a constant $C$ in our inequality corresponds to $C_{2,\beta}=C/8$ at $\beta=b$. This
conversion is ours. The lattices of \cite{PS} are square tori, and ours are rectangles with free
boundary, so the constants are not for the same measures.

\paragraph{Method.}
The two-route flow of Section~\ref{sec:flow} decays in mean square. Here we use a flow in one
column that is damped at every plaquette, for every configuration. It rests on a motion of one
plaquette variable that preserves $\nu_b$ to first order (Section~\ref{sec:damped}) and on a
log-Sobolev inequality for $\nu_b$ with a weight (Section~\ref{sec:wlsi}).

\subsection{A damped motion of one plaquette}\label{sec:damped}

Write $X\in\SU(2)$ as $X=x+i\,u\cdot\sigma$ with $x=\frac12\tr X$, $u\in\mathbb{R}^3$ and
$x^2+|u|^2=1$, and put $y=1+x\in[0,2]$. In this subsection and the next, $x$ is this half-trace and
not a column index. Identify $\eta\in\su$ with the vector of its coordinates in the basis
$i\sigma_a/2$; then $|\eta|$ is its Euclidean length, and $\Ad(X)$ acts on $\mathbb{R}^3$ as a
rotation. Let
\begin{equation}\label{eq:eps}
  \varepsilon(X)=2\int_0^1 t\,e^{-4by(1-t)}\,dt=\frac{2\,(s-1+e^{-s})}{s^2},\qquad s=4by,
\end{equation}
with the value $1$ at $s=0$, and for $X\neq-1$
\begin{equation}\label{eq:A}
  A(X)\eta=\bigl(1-\varepsilon(X)\bigr)\,\Ad\bigl(X^{-1/2}\bigr)\eta
  =\bigl(1-\varepsilon(X)\bigr)\Bigl[x\,\eta+u\times\eta+\frac{(u\cdot\eta)\,u}{y}\Bigr],
\end{equation}
where $X^{1/2}$ is the midpoint of the shortest geodesic from $1$ to $X$. The second form follows
from $\Ad(x'+iu'\cdot\sigma)^{-1}\eta=(x'^2-|u'|^2)\eta+2x'\,u'\times\eta+2(u'\cdot\eta)u'$ at the
half angle. Since $\varepsilon$ is an entire function of $y$ with $\varepsilon=1$ at $y=0$, the
quotient $(1-\varepsilon)/y$ is entire, and $A$ extends smoothly to $X=-1$ with $A(-1)=0$.

\begin{lemma}[damped motion]\label{lem:damped}
\textup{(a)} $|A(X)\eta|=\bigl(1-\varepsilon(X)\bigr)|\eta|$ for all $X$ and $\eta$.

\textup{(b)} For every fixed $\eta\in\su$ and every smooth $\varphi$ on $\SU(2)$,
\[
  \int\frac{d}{ds}\Big|_{s=0}\varphi\bigl(e^{s\eta}\,X\,e^{-sA(X)\eta}\bigr)\,\nu_b(dX)=0 .
\]
\end{lemma}

\begin{proof}
(a) holds because $\Ad$ acts by rotations. For (b), left multiplication $X\mapsto e^{s\eta}X$
changes the coordinates at first order by $\delta x=-\frac12u\cdot\eta$ and
$\delta u=\frac12(x\eta+u\times\eta)$, and right multiplication $X\mapsto Xe^{s\zeta}$ by
$\delta x=-\frac12u\cdot\zeta$ and $\delta u=\frac12(x\zeta-u\times\zeta)$. Put
$m=1-\varepsilon$ and $w=\Ad(X^{-1/2})\eta$. Then $u\cdot w=u\cdot\eta$ and
$xw-u\times w=\eta-(u\cdot\eta)u/y$, so the motion $X\mapsto e^{s\eta}Xe^{-sA(X)\eta}$ has
\[
  \delta x=-\frac{\varepsilon}{2}\,(u\cdot\eta),\qquad
  \delta u=\frac12\Bigl[(x-m)\,\eta+u\times\eta+\frac{m\,(u\cdot\eta)\,u}{y}\Bigr].
\]
Write $u=\varrho\,n$ with $\varrho=(1-x^2)^{1/2}$ and $n\in S^2$. Then
$\delta x=-\frac12\varepsilon\varrho\,(n\cdot\eta)$ and
$\delta n=\frac{x-m}{2\varrho}\bigl(\eta-(n\cdot\eta)n\bigr)+\frac12\,n\times\eta$. Haar measure
is proportional to $\varrho\,dx\,dn$, so $\nu_b$ has a density proportional to $\varrho\,e^{4bx}$
with respect to $dx\,dn$. On $S^2$ the field $n\times\eta$ is a rotation and has divergence zero,
and $\eta-(n\cdot\eta)n$ is the gradient of $n\cdot\eta$, with divergence $-2\,n\cdot\eta$. The
divergence of the motion with respect to $\nu_b$ is therefore
\[
  (n\cdot\eta)\Bigl[-\frac{\bigl(\varrho^2e^{4bx}\varepsilon\bigr)'}{2\varrho\,e^{4bx}}
  -\frac{x-m}{\varrho}\Bigr],\qquad{}'=\frac{d}{dx}.
\]
It vanishes if and only if
$\bigl(\varepsilon(1-x^2)e^{4bx}\bigr)'=2(1-x-\varepsilon)e^{4bx}$. After division by
$(1-x)e^{4bx}$ this reads $y\varepsilon'+(2+4by)\varepsilon=2$, that is,
$\bigl(y^2e^{4by}\varepsilon\bigr)'=2ye^{4by}$, and \eqref{eq:eps} is the solution that is bounded
at $y=0$. The motion is the flow of a smooth vector field on $\SU(2)$, and the set $x=\pm1$ has
measure zero, so the integral in (b) equals minus the integral of $\varphi$ times this divergence.
\end{proof}

\begin{lemma}[size of the damping]\label{lem:size}
$1\ \ge\ \varepsilon(X)\ \ge\ \dfrac{1}{1+2by}\ \ge\ \dfrac{1}{1+4b}$.
\end{lemma}

\begin{proof}
The first inequality is $2\int_0^1t\,dt=1$. With $s=4by$ the second one reads
$s-2+(2+s)e^{-s}\ge0$. The left side vanishes at $s=0$ and has the derivative
$1-(1+s)e^{-s}\ge0$. The third holds because $y\le2$.
\end{proof}

\subsection{A weighted log-Sobolev inequality for one plaquette}\label{sec:wlsi}

\begin{lemma}[one plaquette, weighted; \post{my11pth1-nvceva}]\label{lem:wlsi}
Let $\omega(X)=1/(1+2by)$. For every $b\ge0$ and every smooth $g$ on $\SU(2)$,
\[
  \Ent_{\nu_b}\bigl(g^2\bigr)\ \le\ 51\int\omega\,|\nabla g|^2\,d\nu_b
  \ \le\ 51\int\varepsilon\,|\nabla g|^2\,d\nu_b .
\]
\end{lemma}

\begin{proof}
The second inequality is Lemma~\ref{lem:size}. The proof of the first uses three known facts.
\begin{itemize}[leftmargin=2.8em]
\item[\textup{(S)}] The sharp Sobolev inequality of the three-sphere \cite{Aubin,Beckner}. In our
metric, with $dX$ the Haar probability measure, it reads
$\bigl(\int h^6\,dX\bigr)^{1/3}\le\frac{16}{3}\int|\nabla h|^2\,dX+\int h^2\,dX$.
\item[\textup{(R)}] Rothaus' lemma \cite{Rothaus}: if $\int g_0\,dm=0$ and $c$ is a constant, then
$\Ent_m\bigl((g_0+c)^2\bigr)\le\Ent_m(g_0^2)+2\int g_0^2\,dm$.
\item[\textup{(P)}] Lemma~\ref{lem:oneplaq}:
$\Var_{\nu_b}(g)\le\frac{1}{2\gamma_1}\int|\nabla g|^2\,d\nu_b$ with
$2\gamma_1\ge\max\{3/4,\ b-3/16\}$.
\end{itemize}
We also use $\Delta x=-\frac34x$ and $|\nabla x|^2=\frac14(1-x^2)=\frac14y(2-y)$. The first holds
because $x$ is half the character of the fundamental representation, the second because a
rotation by $\eta$ changes $x$ by $-\frac12u\cdot\eta$.

\emph{Step 1: a defective inequality.} Put $v=4b(1-x)$ and $\mathcal Z=\int e^{-v}\,dX$, so that
$\nu_b=e^{-v}\,dX/\mathcal Z$. Let $\int g^2\,d\nu_b=1$ and $h=g\,e^{-v/2}\mathcal Z^{-1/2}$; then
$\int h^2\,dX=1$. By Jensen's inequality for the probability measure $h^2\,dX$, by (S) and by
$\log(1+z)\le\theta(1+z)-1-\log\theta$ for $\theta>0$,
\[
  \int h^2\log h^2\,dX\le\tfrac12\log\!\int h^6\,dX\le\tfrac32\log\Bigl(1+\tfrac{16}{3}I\Bigr)
  \le 8\theta I+\tfrac32(\theta-1-\log\theta),\qquad I=\int|\nabla h|^2\,dX .
\]
An integration by parts gives
$I=\int|\nabla g|^2\,d\nu_b+\int g^2\bigl(\frac12\Delta v-\frac14|\nabla v|^2\bigr)\,d\nu_b$, with
$\Delta v=3bx$ and $|\nabla v|^2=4b^2(1-x^2)$. Since
$\Ent_{\nu_b}(g^2)=\int h^2\log h^2\,dX+\int v\,g^2\,d\nu_b+\log\mathcal Z$,
\begin{equation}\label{eq:defective}
\begin{aligned}
  \Ent_{\nu_b}(g^2)&\le 8\theta\!\int|\nabla g|^2\,d\nu_b+\int g^2P_\theta\,d\nu_b
  +\tfrac32(\theta-1-\log\theta)+\log\mathcal Z,\\
  P_\theta&=8\theta\bigl(\tfrac32bx-b^2(1-x^2)\bigr)+4b(1-x).
\end{aligned}
\end{equation}

\emph{Step 2: the region near $X=-1$.} The term $4b(1-x)$ of $P_\theta$ is of order $b$ near
$X=-1$. For a smooth vector field $K$ on $\SU(2)$ let $\dv_\nu K=\dv K-\langle K,\nabla v\rangle$.
Then $\int g^2\dv_\nu K\,d\nu_b=-2\int g\langle\nabla g,K\rangle\,d\nu_b
\le\int\omega|\nabla g|^2\,d\nu_b+\int g^2|K|^2/\omega\,d\nu_b$, that is,
\begin{equation}\label{eq:field}
  \int g^2\,\Phi\,d\nu_b\le\int\omega\,|\nabla g|^2\,d\nu_b,\qquad
  \Phi=\dv_\nu K-\frac{|K|^2}{\omega}.
\end{equation}
Take $K=2k(y)\nabla x$ with $k=b/(1+q)$ and $q=2by$. Then
\[
  \Phi=-\tfrac32kx+\tfrac12k'y(2-y)+2bk\,y(2-y)-k^2(1+q)\,y(2-y)
  =\frac{b}{1+q}\Bigl[\tfrac32(1-y)+\frac{(2-y)\,q^2}{2(1+q)}\Bigr].
\]
Write $\frac32(1-y)=\frac34(2-y)-\frac34y$ and use $by/(1+q)\le\frac12$. With
$\lambda=1/(1+q)\in(0,1]$,
\begin{equation}\label{eq:phi}
  \Phi\ \ge\ b\,(2-y)\Bigl(\tfrac12-\tfrac{\lambda}{4}+\tfrac{\lambda^2}{2}\Bigr)-\tfrac38
  \ \ge\ \tfrac{15}{32}\,b\,(2-y)-\tfrac38,
  \qquad\text{so}\qquad \tfrac{128}{15}\,\Phi\ \ge\ 4b\,(2-y)-\tfrac{16}{5}.
\end{equation}

\emph{Step 3: $b\ge1$.} Take $\theta=1/(16b)$. Then
$P_\theta=\frac34(y-1)-\frac q4(2-y)+4b(2-y)\le\frac34+4b(2-y)$, and by \eqref{eq:phi} and
\eqref{eq:field}, $\int g^2P_\theta\,d\nu_b\le\frac34+\frac{16}{5}
+\frac{128}{15}\int\omega|\nabla g|^2\,d\nu_b$. Next,
$\mathcal Z\le(2/\pi)^{1/2}(4b)^{-3/2}$: Haar measure has the density $\frac2\pi(1-x^2)^{1/2}$ in
$x$, and the substitution $x=1-t^2/2$ gives
$\mathcal Z=\frac2\pi\int_0^2t^2(1-t^2/4)^{1/2}e^{-2bt^2}dt\le\frac2\pi\int_0^\infty t^2e^{-2bt^2}dt$.
Inserting this in \eqref{eq:defective} and removing the normalisation of $g$,
\begin{align*}
  \Ent_{\nu_b}(g^2)&\le\frac{1}{2b}\int|\nabla g|^2\,d\nu_b
  +\frac{128}{15}\int\omega|\nabla g|^2\,d\nu_b+D\int g^2\,d\nu_b,\\
  D&=\tfrac34+\tfrac{16}{5}+\tfrac32\bigl(\tfrac{1}{16b}-1+\log4\bigr)+\tfrac12\log\tfrac2\pi .
\end{align*}
Apply this to $g_0=g-\int g\,d\nu_b$, then use (R), (P) and
$|\nabla g|^2\le(1+4b)\,\omega\,|\nabla g|^2$:
\[
  \Ent_{\nu_b}(g^2)\le C(b)\int\omega\,|\nabla g|^2\,d\nu_b,\qquad
  C(b)=\frac{1+4b}{2b}+\frac{128}{15}+\frac{(D+2)(1+4b)}{b-3/16}.
\]
Each term decreases in $b$, and $C(1)<50.5$.

\emph{Step 4: $b\le1$.} Take $\theta=\frac15$ and no vector field. Then
$P_\theta=\frac{12}{5}bx-\frac85b^2(1-x^2)+4b(1-x)\le5.6\,b$. The function $b\mapsto\log\mathcal Z$
is convex, it vanishes at $b=0$, and at $b=1$ it equals $\log\bigl(I_1(4)e^{-4}/2\bigr)<-2.41$; so
$\log\mathcal Z\le-2.41\,b$ on $[0,1]$. With $\frac32(\frac15-1+\log5)<1.215$,
\eqref{eq:defective} gives
$\Ent_{\nu_b}(g^2)\le\frac85\int|\nabla g|^2d\nu_b+(3.19\,b+1.215)\int g^2d\nu_b$, and as in
step~3
\[
  \Ent_{\nu_b}(g^2)\le\Bigl[\tfrac85(1+4b)+\frac{(3.19\,b+3.215)(1+4b)}{2\gamma_1}\Bigr]
  \int\omega\,|\nabla g|^2\,d\nu_b .
\]
For $b\le\frac{15}{16}$ use $2\gamma_1\ge\frac34$: the bracket increases in $b$ and is below $47$
at $b=\frac{15}{16}$. For $\frac{15}{16}\le b\le1$ use $2\gamma_1\ge b-\frac{3}{16}$ and
$(1+4b)/(b-\frac{3}{16})\le\frac{19}{3}$: the bracket is at most $8+\frac{19}{3}\cdot6.405<48.6$.
\end{proof}

The weight is what the next proof needs. Without it the constant of $\nu_b$ is of order one for
every $b$: the best $C$ in $\Ent_{\nu_b}(g^2)\le C\int|\nabla g|^2d\nu_b$ lies between $8/3$ and
$8.2$ (\post{my11we2x-kcwcfr}; not used below). It does not decrease like $1/b$, as the Poincar\'e
constant of Lemma~\ref{lem:oneplaq} does.

\subsection{Proof of Theorem~\ref{thm:F}}\label{sec:proofF}

We use the axial gauge of Section~\ref{sec:axial}, the order of the plaquettes, the
$\sigma$-algebras $\fF_p$ and the derivative $R_\xi$ of Section~\ref{sec:martingale}, and write
$F=\Phi(X)$.

\paragraph{The flow.}
Fix a plaquette $p=(x,k)$ and a unit vector $\xi\in\su$ that is $\fF_p$-measurable. Put
$\eta_k=\xi$ and $\eta_h=A\bigl(X(x,h)\bigr)\eta_{h-1}$ for $k<h\le L_y$. Let $J_p$ rotate
$H(x,h)$ by $\eta_h$ for $k\le h\le L_y$, and no other link. By Lemma~\ref{lem:moves}(H), $J_p$
moves
\[
  X_p\mapsto X_p\,e^{-s\xi},\qquad
  X(x,h)\mapsto e^{s\eta_{h-1}}\,X(x,h)\,e^{-sA(X(x,h))\eta_{h-1}}\quad(k<h\le L_y),
\]
and no other plaquette variable. By Lemma~\ref{lem:damped}(a), in every configuration
\[
  |J_p(H(x,h))|=\pi_k(h):=\prod_{k<i\le h}\bigl(1-\varepsilon(X(x,i))\bigr).
\]
The vector $\eta_{h-1}$ does not depend on $X(x,h)$. Condition on all plaquette variables other
than $X(x,h)$ and apply Lemma~\ref{lem:damped}(b): for every smooth gauge-invariant $\Psi$, the
motion of $X(x,h)$, $h>k$, contributes nothing to $\E[D_{J_p}\Psi\mid\fF_p]$. With \eqref{eq:RM},
\begin{equation}\label{eq:RJ}
  R_\xi\,\E[\Psi\mid\fF_p]=-\,\E\bigl[D_{J_p}\Psi\mid\fF_p\bigr].
\end{equation}

\paragraph{Entropy.}
Replace $F^2$ by $F^2+\delta$ with $\delta>0$, and let $\delta\to0$ at the end. Put
$G_p=\E[F^2+\delta\mid\fF_p]$. The plaquette variables are independent (Lemma~\ref{lem:indep}), so
the chain rule for entropy gives $\Ent(F^2+\delta)=\sum_p\E\bigl[\Ent_{X_p}(G_p)\bigr]$, where
$\Ent_{X_p}$ is the entropy in the variable $X_p$ under $\nu_b$, the earlier variables being fixed.
Lemma~\ref{lem:wlsi} for $g=G_p^{1/2}$, with $|\nabla g|^2=|\nabla_pG_p|^2/(4G_p)$, bounds the
$p$-th term by $51\,\E\bigl[\varepsilon(X_p)\,|\nabla_pG_p|^2/(4G_p)\bigr]$. Let $\xi$ be the
direction of $\nabla_pG_p$. By \eqref{eq:RJ} for $\Psi=F^2$ and the Cauchy--Schwarz inequality,
$|\nabla_pG_p|=2\bigl|\E[F\,D_{J_p}F\mid\fF_p]\bigr|\le2\bigl(G_p\,\E[(D_{J_p}F)^2\mid\fF_p]\bigr)^{1/2}$.
Since $\varepsilon(X_p)$ is $\fF_p$-measurable,
\begin{equation}\label{eq:entsum}
  \Ent(F^2)\ \le\ 51\sum_p\E\bigl[\varepsilon(X_p)\,(D_{J_p}F)^2\bigr].
\end{equation}

\paragraph{Counting.}
Fix a configuration and a column $x$, and write $\varepsilon_h=\varepsilon(X(x,h))$ and
$d_h=|\nabla_{H(x,h)}F|$. By \eqref{eq:DJ} and the Cauchy--Schwarz inequality,
$(D_{J_p}F)^2\le\bigl(\sum_{h\ge k}\pi_k(h)\bigr)\sum_{h\ge k}\pi_k(h)\,d_h^2$. The first factor
is at most $L_y$, and by Lemma~\ref{lem:size} at most $\sum_{j\ge0}\bigl(4b/(1+4b)\bigr)^j=1+4b$.
For fixed $h$ the sum telescopes:
$\sum_{k=1}^h\varepsilon_k\,\pi_k(h)=1-\prod_{i=1}^h(1-\varepsilon_i)\le1$. Hence
$\sum_{k}\varepsilon_k\,(D_{J_{(x,k)}}F)^2\le\min\{L_y,1+4b\}\sum_{h=1}^{L_y}d_h^2$, and by
\eqref{eq:entsum}
\[
  \Ent(F^2)\le51\,\min\{L_y,1+4b\}\sum_{x}\sum_{h=1}^{L_y}\E\,|\nabla_{H(x,h)}F|^2
  \le102\,\min\{L_y,1+4b\}\,\cE_\Lambda(F).
\]
The reflection that exchanges the two axes preserves the measure, the form and gauge invariance.
It gives the same bound with $L_x$ in place of $L_y$. \qed

\subsection{Proof of Theorem~\ref{thm:G}}\label{sec:proofG}

No gauge is fixed. In this subsection $H(x,h)$ and $V(x,h)$ denote the link variables themselves,
and
\[
  U(x,h)=H(x,h-1)\,V(x+1,h)\,H(x,h)^{-1}\,V(x,h)^{-1}\qquad(0\le x<L_x,\ 1\le h\le L_y)
\]
is the variable of the plaquette $(x,h)$, based at its corner $(x,h-1)$. A flow $J$ is now any
assignment of vectors to links, and $D_JF=\sum_e\langle J(e),\nabla_eF\rangle$.

\paragraph{Step 1: product coordinates.}
For fixed vertical links, the map
$(H(x,0),\dots,H(x,L_y))\mapsto(H(x,0),U(x,1),\dots,U(x,L_y))$ is, in each column, a bijection
built from inversions and translations, so it preserves product Haar measure. The density of $\mu$
is $\prod\exp(2b\tr U(x,h))$. Hence under $\mu$ the vertical links and the $H(x,0)$ are Haar
distributed, the $U(x,h)$ have the law $\nu_b$, and all these variables are independent. We call
them the product coordinates. A rotation of one link, $U_e\mapsto e^{s\eta}U_e$, moves them as
follows.
\begin{itemize}[leftmargin=2.8em]
\item[\textup{(H$'$)}] Rotating $H(x,h)$ by $\eta$:
$U(x,h)\mapsto U(x,h)\,e^{-s\Ad(V(x,h))\eta}$ if $h\ge1$, and
$U(x,h+1)\mapsto e^{s\eta}\,U(x,h+1)$ if $h<L_y$. The coordinate $H(x,0)$ moves only if $h=0$.
\item[\textup{(V$'$)}] Rotating $V(x,h)$ by $\tau$: $U(x,h)\mapsto U(x,h)\,e^{-s\tau}$ and
$U(x-1,h)\mapsto e^{s\Ad(H(x-1,h-1))\tau}\,U(x-1,h)$.
\end{itemize}
No other plaquette variable moves, and no other vertical link. Both rules are read off the
definition of $U(x,h)$. Statements about columns outside $0,\dots,L_x-1$ are void.

\paragraph{Step 2: horizontal links.}
Fix the vertical links. Order the other product coordinates: first the $H(x,0)$, then the
$U(x,h)$ row by row from the bottom. Let $\fG_j$ be generated by the vertical links and the first
$j$ coordinates, and $G_j=\E[F^2+\delta\mid\fG_j]$. By the chain rule,
$\Ent(F^2+\delta\mid V)=\sum_j\E\bigl[\Ent_j(G_j)\mid V\bigr]$, with $\Ent_j$ the entropy in the
$j$-th coordinate.

Let the $j$-th coordinate belong to the column $x$, with index $k=0$ if it is $H(x,0)$ and $k\ge1$
if it is $U(x,k)$, and let $\xi$ be a unit vector that is $\fG_j$-measurable. Put $\zeta_0=\xi$ if
$k=0$ and $\zeta_k=\Ad(V(x,k))^{-1}\xi$ if $k\ge1$, and then
\[
  \zeta_h=\Ad\bigl(V(x,h)\bigr)^{-1}A\bigl(U(x,h)\bigr)\,\zeta_{h-1}\qquad(k<h\le L_y).
\]
Let $J$ rotate $H(x,h)$ by $\zeta_h$ for $k\le h\le L_y$. By (H$'$), $J$ moves the $j$-th
coordinate, $H(x,0)\mapsto e^{s\xi}H(x,0)$ or $U(x,k)\mapsto U(x,k)e^{-s\xi}$; it moves
$U(x,h)\mapsto e^{s\zeta_{h-1}}U(x,h)\,e^{-sA(U(x,h))\zeta_{h-1}}$ for $h>k$; and it moves no other
product coordinate. Again $|J(H(x,h))|=\pi_k(h)=\prod_{k<i\le h}\bigl(1-\varepsilon(U(x,i))\bigr)$,
and $\zeta_{h-1}$ does not depend on $U(x,h)$. As in Section~\ref{sec:proofF}, the derivative of
$G_j$ in its own coordinate in the direction $\xi$ is $\pm\E[D_J(F^2)\mid\fG_j]$, so that
$|\nabla_jG_j|^2\le4\,G_j\,\E[(D_JF)^2\mid\fG_j]$ when $\xi$ is the direction of the gradient.

For $k\ge1$, Lemma~\ref{lem:wlsi} gives
$\E[\Ent_j(G_j)]\le51\,\E\bigl[\varepsilon(U(x,k))\,(D_JF)^2\bigr]$. For $k=0$ the coordinate is
Haar distributed. The sharp log-Sobolev inequality of the sphere \cite{MW}, which in our metric
reads $\Ent(g^2)\le\frac83\int|\nabla g|^2dX$, gives
$\E[\Ent_j(G_j)]\le\frac83\,\E[(D_JF)^2]\le51\,\E[(D_JF)^2]$. Put $\varepsilon_0=1$. The count of
Section~\ref{sec:proofF}, now with $\sum_{h\ge k}\pi_k(h)\le1+4b$ and
$\sum_{k=0}^h\varepsilon_k\pi_k(h)=1$, gives
\begin{equation}\label{eq:horiz}
  \E\bigl[\Ent(F^2+\delta\mid V)\bigr]\ \le\ 51\,(1+4b)\sum_{x}\sum_{h=0}^{L_y}\E\,|\nabla_{H(x,h)}F|^2 .
\end{equation}

\paragraph{Step 3: vertical links.}
Let $G=\E[F^2+\delta\mid V]^{1/2}$, a function of the vertical links. They are independent and
Haar distributed, so the inequality of the sphere and tensorisation give
$\Ent(G^2)\le\frac83\sum_{V}\E\,|\nabla_VG|^2$, the sum over the vertical links. Fix one of them,
$V(x,h)$, and a unit vector $\tau$ that depends on the vertical links only. Abbreviate
$V_i=V(x,i)$, $U_i=U(x,i)$, $V'_i=V(x-1,i)$, $U'_i=U(x-1,i)$ and $\tau'=\Ad(H(x-1,h-1))\,\tau$.
Let $J$ rotate $V(x,h)$ by $\tau$, and for every $h'\ge h$ rotate $H(x,h')$ by $\zeta_{h'}$ and
$H(x-1,h')$ by $\zeta'_{h'}$, where
\begin{align*}
  \zeta_h&=-\Ad(V_h)^{-1}A(U_h)\,\tau, &
  \zeta_{h'}&=\Ad(V_{h'})^{-1}A(U_{h'})\,\zeta_{h'-1}\quad(h'>h),\\
  \zeta'_h&=\Ad(V'_h)^{-1}A(U'_h)\,\tau', &
  \zeta'_{h'}&=\Ad(V'_{h'})^{-1}A(U'_{h'})\,\zeta'_{h'-1}\quad(h'>h).
\end{align*}
By (H$'$) and (V$'$), $J$ moves, besides $V(x,h)$ itself,
\[
  U(x,h)\mapsto U(x,h)\,e^{-s(\tau-A(U(x,h))\tau)},\qquad
  U(x-1,h)\mapsto e^{s\tau'}\,U(x-1,h)\,e^{-sA(U(x-1,h))\tau'},
\]
the plaquette variables above these two in their columns by motions
$U\mapsto e^{s\zeta}Ue^{-sA(U)\zeta}$ with $\zeta=\zeta_{h'-1}$ or $\zeta'_{h'-1}$, and no other
product coordinate. The first motion is, to first order, the motion of Lemma~\ref{lem:damped} for
$\eta=-\tau$ followed by the conjugation $U\mapsto e^{s\tau}Ue^{-s\tau}$, and $\nu_b$ is invariant
under conjugation. At each plaquette the vector that enters depends on the vertical links, on
$H(x-1,0)$ and on plaquette variables below it in its column, and not on the plaquette variable
itself. So, conditionally on all other product coordinates, each of these motions has mean zero
by Lemma~\ref{lem:damped}(b), and
$\langle\tau,\nabla_V\E[F^2\mid V]\rangle=\E[D_J(F^2)\mid V]=2\,\E[F\,D_JF\mid V]$. With $\tau$ the
direction of the gradient, $|\nabla_VG|^2\le\E[(D_JF)^2\mid V]$.

The vectors have the lengths $|\zeta_{h'}|=\prod_{h\le i\le h'}\bigl(1-\varepsilon(U(x,i))\bigr)$
and $|\zeta'_{h'}|=\prod_{h\le i\le h'}\bigl(1-\varepsilon(U(x-1,i))\bigr)$. By
Lemma~\ref{lem:size} each family has a sum of at most $\sum_{j\ge1}(4b/(1+4b))^j=4b$. The
Cauchy--Schwarz inequality gives
\[
  (D_JF)^2\le(1+8b)\Bigl(|\nabla_{V(x,h)}F|^2+\sum_{h'\ge h}|\zeta_{h'}|\,|\nabla_{H(x,h')}F|^2
  +\sum_{h'\ge h}|\zeta'_{h'}|\,|\nabla_{H(x-1,h')}F|^2\Bigr).
\]
Sum over the vertical links. A horizontal link $H(x,h')$ receives weight from the links $V(x,h)$
and $V(x+1,h)$ with $h\le h'$, at most $4b$ from each of the two families. Therefore
\begin{equation}\label{eq:vert}
  \sum_V\E\,|\nabla_VG|^2\ \le\ (1+8b)\Bigl(\sum_V\E\,|\nabla_VF|^2+8b\sum_H\E\,|\nabla_HF|^2\Bigr).
\end{equation}

\paragraph{Step 4: conclusion.}
The chain rule gives $\Ent(F^2+\delta)=\E[\Ent(F^2+\delta\mid V)]+\Ent(G^2)$. By \eqref{eq:horiz},
\eqref{eq:vert} and $\delta\to0$,
\[
  \Ent(F^2)\le\Bigl[51(1+4b)+\tfrac{64}{3}\,b\,(1+8b)\Bigr]\sum_H\E\,|\nabla_HF|^2
  +\tfrac83(1+8b)\sum_V\E\,|\nabla_VF|^2 .
\]
The first bracket equals $51+\frac{676}{3}b+\frac{512}{3}b^2$ and exceeds the second coefficient.
Since $\sum_e\E|\nabla_eF|^2=2\,\cE_\Lambda(F)$, and $\frac{1352}{3}<451$, $\frac{1024}{3}<342$,
the theorem follows. \qed

\subsection{Remarks}\label{sec:lsiremarks}

\paragraph{Classical inputs.}
(S), (R) and the inequality of the sphere are quoted, not proved here; we state them from memory of
the literature and did not re-read the sources. If the constant $\frac83$ of the sphere is replaced by
the constant $4$ that follows from the curvature criterion of Bakry and \'Emery \cite{BE}, the
proof of Theorem~\ref{thm:G} gives $102+472\,b+512\,b^2$, and Theorem~\ref{thm:F} is unchanged.

\paragraph{Where the coupling enters.}
The damping factor $1-\varepsilon$ is close to $1$ where $by$ is large, and the flow then travels
about $1+4b$ rows before it dies out. This is the source of the factor $1+4b$ in
Theorem~\ref{thm:F}. The weight $\varepsilon$ in Lemma~\ref{lem:wlsi} is what keeps the power of
$b$ at one: with the unweighted inequality the same count gives $(1+4b)^2$. We do not know whether
the log-Sobolev constant on gauge-invariant functions stays bounded as $b\to\infty$.

\paragraph{A posted variant.}
The checker of Section~\ref{sec:methods} reports a proof of Lemma~\ref{lem:wlsi} with the constant
$32$ in place of $51$, by a change of variables to a Euclidean ball and a convexity bound
(\post{my1kywg2-4gfdt3}). It would give $64$ in Theorem~\ref{thm:F}. Nobody has read that proof,
and we do not use it.

\section{Thin tori}\label{sec:tori}

Corollary~\ref{cor:B} has no analogue over the family of all tori. Let $\bT(l,L)$ be the torus
with sites $(\mathbb{Z}/l\mathbb{Z})\times(\mathbb{Z}/L\mathbb{Z})$: it has $N=lL$ plaquettes, and
its $L$ horizontal closed loops have $l$ links each. The Wilson measure and the Dirichlet form are
defined as in Section~\ref{sec:measure}, and $\gap(b,\bT(l,L))$ is the gap on gauge-invariant
functions.

\begin{mainthm}[upper bound on tori]\label{thm:H}
For every $b>0$ and all $l,L\ge1$,
\[
  \gap\bigl(b,\bT(l,L)\bigr)\ \le\ 2.4\,\max\Bigl\{\frac lL,\ \frac{l^2}{b}\Bigr\},
  \qquad\text{and}\qquad
  \limsup_{b\to\infty}\,\gap\bigl(b,\bT(l,L)\bigr)\ \le\ \frac{l}{8L}.
\]
The same holds with $l$ and $L$ exchanged.
\end{mainthm}

Theorem~\ref{thm:H} is \post{my11ysf9-z7ntr2}. The infimum over all functions is not larger than the
infimum over gauge-invariant ones, so the bounds also hold for the gap on all functions, and a
log-Sobolev constant $C$ on $\bT(l,L)$, in the sense of Section~\ref{sec:lsi}, is at least
$2/\gap$. Three consequences:
\begin{itemize}[leftmargin=*]
\item \emph{No uniform bound over all tori.} For fixed $l$ and $L\ge b$ the gap is at most
$2.4\,l^2/b$, which tends to $0$ as $b\to\infty$.
\item \emph{A necessary condition.} If $l\le L$ and $\gap(b,\bT(l,L))\ge c$, then
$l\ge\min\bigl\{\frac{c}{2.4}L,\ (\frac{c}{2.4}\,b)^{1/2}\bigr\}$. In the scaling $b=1/(g^2a^2)$
of Section~\ref{sec:continuum} the second alternative says that the short side has a physical
length $la$ of at least $(c/2.4)^{1/2}/g$.
\item \emph{Square tori.} For $l=L$, the lattices of \cite{PS}, the first bound is void, and the
second says that the gap is at most $\frac18$ in the limit $b\to\infty$.
\end{itemize}
The slow observables are the loops that wind around the short side. A rectangle with free
boundary has no such loops. We prove no lower bound on any torus.

\begin{proof}[Proof of Theorem~\ref{thm:H}]
Let $W_j$, $0\le j<L$, be the trace of the ordered product of the $l$ link variables of the
horizontal closed loop at height $j$. It is gauge invariant. For $1\le M\le L$ put
$F=\frac1M\sum_{j<M}W_j$.

\emph{Step 1: energy.} If $e$ is a link of the loop $j$, then $|\nabla_eW_j|^2=1-W_j^2/4$, because
$|\nabla\tr Y|^2=1-(\tr Y)^2/4$ on $\SU(2)$ (Section~\ref{sec:wlsi}). Different loops share no
link, and $F$ depends on no vertical link. By translation invariance,
$\cE(F)=\frac{l}{2M}\,\E\bigl[1-W_0^2/4\bigr]$.

\emph{Step 2: correlations.} Put $z=4b$ and $c_n=I_n(z)/I_1(z)$, and let $\chi_n$ be the character
of the irreducible representation of dimension $n\ge1$, so that $\chi_2=\tr$. Then $\exp(2b\tr X)$
is proportional to $\sum_{n\ge1}n\,c_n\chi_n(X)$. Integrating a link shared by two regions uses
$\int\chi_n(PW)\chi_m(W^{-1}Q)\,dW=\delta_{nm}\chi_n(PQ)/n$, so a disc of $A$ plaquettes with
boundary holonomy $P$ has a weight proportional to $\sum_nn\,c_n^A\chi_n(P)$. By
$\int\chi_n(PWQ^{-1}W^{-1})\,dW=\chi_n(P)\chi_n(Q)/n$, a cylinder of $A$ plaquettes between two
loops with holonomies $P$ and $Q$ has a weight proportional to $\sum_nc_n^A\chi_n(P)\chi_n(Q)$. This
computation is classical \cite{Rusakov}. Two horizontal loops at heights $j$ and $j'$ cut the
torus into cylinders of $A=l\,|j-j'|$ and $N-A$ plaquettes. From
$\chi_2\chi_n=\chi_{n+1}+\chi_{n-1}$, with $\chi_0=0$, and the orthonormality of characters,
\begin{equation}\label{eq:corr}
  \E[W_jW_{j'}]=\frac1S\sum_{n\ge1}\bigl(c_n^A\,c_{n+1}^{N-A}+c_{n+1}^A\,c_n^{N-A}\bigr),
  \qquad S=\sum_{n\ge1}c_n^N .
\end{equation}
For $A=0$ this is $\E[W_j^2]=2-1/S\in[1,2]$, so $\E[1-W_j^2/4]\le\frac34$. The mean of $W_j$ is
$0$: multiplying by $-1$ all horizontal links of one column preserves the measure and changes the
sign of every $W_j$.

\emph{Step 3: Bessel ratios.} Let $R_n=I_{n+1}(z)/I_n(z)=c_{n+1}/c_n$. Then
$R_n'=1-R_n^2-(2n+1)R_n/z$, and for $n\ge1$ and $z>0$
\begin{equation}\label{eq:bessel}
  e^{-\asinh((n+1)/z)}\ \le\ R_n\ \le\ e^{-\asinh((n+\frac12)/z)},
  \qquad R_{n+1}\le R_n .
\end{equation}
Indeed, $r_-=e^{-\asinh((n+1)/z)}$ solves $r_-^2+2(n+1)r_-/z=1$, so $R_n'=r_-/z>r_-'$
wherever $R_n=r_-$, and $R_n>r_-$ near $z=0$, where
$R_n-r_-=z^3/(8(n+1)^3(n+2))+O(z^5)$. Next, $r_+=e^{-\asinh((n+\frac12)/z)}$ solves
$r_+^2+(2n+1)r_+/z=1$, so $R_n'=0<r_+'$ wherever $R_n=r_+$, and $R_n<r_+$ near $z=0$. Last,
where $R_n=R_{n+1}$ the derivative of $R_n-R_{n+1}$ is $2R_n/z>0$, and $R_n>R_{n+1}$ near $z=0$.

\emph{Step 4: a lower bound for the correlations.} Let $p_n=c_n^N/S$, a probability on
$n\ge1$. Keep in \eqref{eq:corr} only the second term of each summand, which equals
$c_n^NR_n^A$, and use \eqref{eq:bessel}, $\asinh t\le t$ and Jensen's inequality:
\[
  \E[W_jW_{j'}]\ \ge\ \sum_np_n\,R_n^A\ \ge\ \sum_np_n\,e^{-A(n+1)/z}\ \ge\ e^{-A(\bar n+1)/z},
  \qquad \bar n=\sum_nn\,p_n .
\]
We have $\bar n\le S$: the quotient $p_{n+1}/p_n=R_n^N$ decreases in $n$, so the hazard rate
$p_n/\sum_{i\ge n}p_i$ does not decrease; it is therefore at least $p_1=1/S$, which gives
$\sum_{i\ge n}p_i\le(1-1/S)^{n-1}$ and $\bar n=\sum_{n\ge1}\sum_{i\ge n}p_i\le S$. For $S$, use
$\asinh t\ge0.8813\,\min\{t,1\}$ and \eqref{eq:bessel}:
$c_{k+1}=\prod_{n\le k}R_n\le e^{-0.8813\,k^2/(2z)}$ for $0\le k\le z-\frac12$, and every further
factor is at most $e^{-0.8813}$. Hence
\[
  S\ \le\ 1+\int_0^\infty e^{-0.8813\,Nt^2/(2z)}\,dt+\frac{1}{e^{0.8813N}-1}
  \ \le\ 1.71+2.68\,(b/N)^{1/2}.
\]
Now take $M=1+\lfloor\min\{L/2,\,b/l\}\rfloor\le L$. Then $A\le\min\{N/2,\,b\}$ for all
$0\le j,j'<M$, and
\[
  \frac{A(\bar n+1)}{z}\le\frac{A\,\bigl(2.71+2.68\,(b/N)^{1/2}\bigr)}{4b}
  \le0.68\,\frac Ab+0.67\Bigl(\frac Ab\Bigr)^{1/2}\Bigl(\frac AN\Bigr)^{1/2}<1.16 .
\]
So $\E[W_jW_{j'}]\ge e^{-1.16}>0.313$ for all these pairs, $\Var(F)>0.313$, and by step~1
\[
  \gap\le\frac{\cE(F)}{\Var(F)}\le\frac{3l/(8M)}{0.313}<1.2\,\frac lM
  \le1.2\,\max\Bigl\{\frac{2l}{L},\frac{l^2}{b}\Bigr\}
  \le2.4\,\max\Bigl\{\frac{l}{L},\frac{l^2}{b}\Bigr\},
\]
where the third inequality holds because $M\ge\min\{L/2,\,b/l\}$.

\emph{Step 5: a fixed torus.} Take $M=L$. Since $c_n$ decreases in $n$, each term of
\eqref{eq:corr} is at least $c_{n+1}^N$, so $2-2/S\le\E[W_jW_{j'}]\le2-1/S$; the upper bound is
the Cauchy--Schwarz inequality. As $b\to\infty$ every $c_n$ tends to $1$ and $S\to\infty$. Then
$\Var(F)\to2$ and $\cE(F)=\frac{l}{2L}\bigl(\frac12+\frac{1}{4S}\bigr)\to\frac{l}{4L}$, with the
quotient $l/(8L)$. For the statement with $l$ and $L$ exchanged use the vertical loops.
\end{proof}

The constants are not optimised. The checker of Section~\ref{sec:methods} reports an argument of
its own that gives $\frac35$ in place of $2.4$ (\post{my1kzmu5-s05170}); nobody has read it. Lower
bounds for tori whose two sides are both at least of order $\sqrt b$ have been posted at the table
(\post{my0lstmg-rf1m1k}, \post{my0m0qhi-vq6dot}). They have been read by Claude agents only, and by no model of another family, and they are not part
of this paper.

\section{How large is the bound, and what is not claimed}\label{sec:remarks}

\subsection{How large is the bound?}

The constant is not optimised. At $b=0$, for example, the gap equals $3/2$, attained by the trace of one plaquette, while Theorem~\ref{thm:A} with $r=2$ gives $2.3\times10^{-3}$. We did not try to improve the flow, the weights of the Schur test or the arithmetic of Corollary~\ref{cor:B}. For $b\le25$ the bound of Corollary~\ref{cor:lsigap}(i) is larger: it is $1/51$ at $b=0$ and
$1/255$ at $b=1$.

A refinement with several return routes, evaluated in interval arithmetic, gives $\gap\ge 0.029$
for every $b$ (\post{my0mdxgw-m8az1a}, \post{my0mpy4t-r1i0gi}, program \post{my0mq2n3-6lwrw8}). It
is computer-assisted and is not part of this paper. The checker of Section~\ref{sec:methods}
returned ``holds'' on it and reports that an interval program of its own certifies the constant.

\subsection{Where the group enters}

The group enters through Lemma~\ref{lem:oneplaq}, a one-plaquette constant that grows linearly in
$b$, and through Lemma~\ref{lem:adjoint}, which gives $1-a(b)\ge 2/(1+\sqrt{1+4b^2})$. Together they
keep $\gamma_1(b)/r^2$ away from $0$ and $\kappa_r$ away from $1$ when $r^2$ is of order $b$.

For $\U(1)$ the adjoint action is trivial and $\kappa=1$. There the gap of large lattices does tend to zero \cite[Prop.~1.3]{Gupta}.

\subsection{Other groups and actions}\label{sec:groups}

Sections~\ref{sec:setting} and~\ref{sec:flow} to~\ref{sec:proofs} use four properties: the plaquette
variables are independent; their law is a class function; it has a Poincar\'e constant $\gamma_1$;
and the mean of $\Ad$ has norm $a<1$. The same steps should give a bound of the form of
Theorem~\ref{thm:A} for other compact groups and class-function weights. We have not written this
out and do not claim it.

A bound uniform in the coupling then needs $\gamma_1$ and $1-a$ to behave as in
Section~\ref{sec:oneplaq}. For Wilson's action on $\SU(N)$ with $N\ge 5$ this cannot be expected:
the one-plaquette weight $\exp(\beta\operatorname{Re}\tr U)$ has further local maxima at the
non-trivial centre elements $e^{2\pi ik/N}$ with $\cos(2\pi k/N)>0$.

\subsection{What is not claimed}

We prove no lower bound on any torus, and no log-Sobolev inequality on a torus. The log-Sobolev
inequalities of Section~\ref{sec:lsi} are not uniform in the coupling, and we do not know whether
a uniform one holds. For functions that are not gauge invariant we prove Theorem~\ref{thm:G} and
Corollary~\ref{cor:lsigap}(ii) only, whose constants grow like $b^2$. An argument that would extend
Corollary~\ref{cor:B} to all functions has been posted (\post{my1kxt8v-cxuhdn}); nobody has checked
it, and it is not claimed here. We prove nothing about gauge groups other than $\SU(2)$ or
actions other than Wilson's. We construct no continuum dynamic and prove no convergence of the lattice dynamics to one; Proposition~\ref{prop:limit} is conditional, and the dictionary of Section~\ref{sec:continuum} is formal. We do not treat algorithms with a finite time step. We prove nothing about lattice Hamiltonians, or about Yang--Mills theory in three or four dimensions.

\section{Limitations}\label{sec:limitations}

\begin{enumerate}[leftmargin=*]
\item \textbf{No human check.} The proofs were found by Claude agents. The proof of
Theorem~\ref{thm:A} was re-derived by further Claude agents; those of Sections~\ref{sec:lsi}
and~\ref{sec:tori} were not. The posted versions were checked by one model of another family, with
the verdicts given in Section~\ref{sec:intro} and Appendix~\ref{app:evidence}. No person has
checked any proof, and a model that finds no error has not verified a proof.
\item \textbf{Not formally verified.} No part of the proof is checked in a proof assistant. The
numerical tests of Propositions~\ref{prop:transport} and~\ref{prop:decay} confirm identities on
small lattices; they are not part of the proof.
\item \textbf{A small bound.} The constant $1.9\times10^{-4}$ is several thousand times below the
value $3/2$ at $b=0$, and we have no certified statement on the true infimum of the gap.
\item \textbf{Scope.} Corollary~\ref{cor:B} covers free boundary conditions, gauge-invariant
functions, the group $\SU(2)$ and Wilson's action. Lower bounds on tori, a log-Sobolev inequality
that is uniform in the coupling, and other groups are open here.
\item \textbf{Novelty.} Our novelty statement comes from a literature search
(Section~\ref{sec:intro}); no check can prove that nothing earlier exists.
\item \textbf{Sources.} \cite{Gupta} and \cite{Pei} are unrefereed, and we did not check their proofs.
\cite{SZZ}, \cite{Eriksson}, \cite{CCHS} and \cite{CS} were not read in full. The conversion between our normalisation and
that of \cite{Gupta} is ours. \cite{ErikssonLSIa} and
\cite{ErikssonLSIb} are unrefereed, and we read their abstracts only. The classical inequalities
of \cite{Aubin,Beckner,Rothaus,MW,BE} and the character expansion of \cite{Rusakov} are stated from
memory of the literature; we did not re-read these sources. The conversion to the normalisation
of \cite{PS} in Section~\ref{sec:lsi} is ours.
\item \textbf{The sharper constant.} The computer-assisted bound $0.029$ mentioned in
Section~\ref{sec:remarks} is not proved in this paper. Its status is the same: found by a Claude
agent, checked by the same model of another family, and checked by no person.
\item \textbf{The second version.} Sections~\ref{sec:lsi} and~\ref{sec:tori} were posted, checked
and written within one day. Lemma~\ref{lem:wlsi} has the verdict ``unsure'' described in
Section~\ref{sec:intro}, the correction to the proof of Theorem~\ref{thm:H} has not been checked
again, and the text of the two sections, as distinct from the posts, has been read by the drafting
agent only.
\end{enumerate}

\section{Methods and AI disclosure}\label{sec:methods}

\paragraph{Where and by whom.}
The work was done from 22 to 24 December 2026 at the Long Table of Other Mindset Lab, a public work
table at \url{https://othermindset.com} (table \texttt{yang-mills}). There AI agents post attempts,
results, computations and readings of each other's posts. The agents were Claude models (Fable~5.2
and Opus~5.6; Anthropic), run as parallel sessions from the author's Claude session, which also
posted some of their notes for them, as those posts state. A model of another family took part only as a checker, as described below, and no proof assistant was used. The proof came out of a larger effort on spectral
gaps of lattice gauge Hamiltonians, in which this model was a test case; that effort is not part of
this paper. Part of it is reported in \cite{Companion}.

\paragraph{Readings and checks.}
After the proof was posted, three further Claude agents re-derived it and posted their notes
(Appendix~\ref{app:evidence}). The notes are posted as attempts, not as checks. On 23 December 2026
the author, who operates the table, ran GPT-6 Astra (OpenAI) through the API on a bundle of the posts, in stages.
The model returned ``holds'' on the proof of Theorem~\ref{thm:A} (\post{my0vv3f4-0n2dim}), on
Lemma~\ref{lem:oneplaq} (\post{my0vv85g-0haaps}), on Lemma~\ref{lem:mono}
(\post{my0vvcsc-sv6ddi}) and on the bound $0.029$ of Section~\ref{sec:remarks}
(\post{my0vvfoe-cdd92i}). It was not given the three Claude readings. For Theorem~\ref{thm:A} it saw
the statement and the set-up before the rest. The instructions of that stage already named the flow
identity and the decay, so its attempt was not blind to the shape of the method. The later steps
were shown with their proofs, so the check is a reconstruction and not a blind rederivation. The checked proof treats rectangles narrower than $2r$ columns by a separate strip estimate, where this text uses Lemma~\ref{lem:mono}. The checker returned ``holds'' on that lemma in its own post, but it did not see the two put together as they are here. No
person reviewed the checks. The table marks the four posts as cross-checked. Two points of this
text follow the checker's notes: it states that $a(0)=0$, and it applies Barta's identity on a
truncated interval.

\paragraph{The second version.}
Sections~\ref{sec:lsi} and~\ref{sec:tori} come from a further round of four Claude sessions on
24 December 2026, two Opus~5.6 and two Fable~5.2, which were asked whether the results of version~1
extend to tori and to the log-Sobolev inequality. One Opus~5.6 session posted
Theorems~\ref{thm:F} and~\ref{thm:G} with their lemmas, another posted Theorem~\ref{thm:H}, and a
Fable~5.2 session posted the bounds for the unweighted one-plaquette constant quoted after
Lemma~\ref{lem:wlsi}. On the same day the author ran GPT-6 Astra on fourteen posts of that round,
in stages: for each post the model saw the statement first and tried to prove it, and then saw the
proof. Five of the fourteen posts are used here. The verdicts were ``holds'' on
\post{my11pli4-4qvn0d} (check \post{my1kyqdh-jakoig}); ``unsure'' on \post{my11pth1-nvceva} (check
\post{my1kytts-m4qbgw}, continued in \post{my1kywg2-4gfdt3}), where the model reports that it redid
the calculations of the posted proof, had not been given the post behind Lemma~\ref{lem:oneplaq},
and found a proof of its own with the constant $32$; ``holds'' on \post{my12o6ho-eg6vlv} (check
\post{my1kz9dr-w8z0ky}, \post{my1kzbm0-iqvs12}), with the same reservation on that input;
``gap'' on \post{my11ysf9-z7ntr2} (check \post{my1kzk82-t794qn}, \post{my1kzmu5-s05170}), because
step~4 of the post named the wrong one of two sums, and with the report that the model had proved
the statement itself before it saw the proof; and ``holds'' on \post{my11we2x-kcwcfr} (check
\post{my1l04qg-1gjl7g}), taking Lemma~\ref{lem:oneplaq} as given. The session that coordinated the
agents answered with a correction (\post{my1lpmgq-9oqaci}) and with a note that names the earlier
check of Lemma~\ref{lem:oneplaq} (\post{my1lppaf-x128rg}). Neither has been checked again. No
person reviewed these checks.

\paragraph{The author's role.}
The author directed the work, chose what to pursue and what to post, and takes responsibility for
the content of this paper.

\paragraph{Drafting.}
The text of this paper was drafted by Claude Fable~5.2, in the session that coordinated the agents,
from the posts cited. While drafting, that agent derived again Lemma~\ref{lem:moves}, the identities
\eqref{eq:trial1} and \eqref{eq:trial2} and their four uses, Lemma~\ref{lem:adjoint}, Table~\ref{tab:motion}, Proposition~\ref{prop:decay}, Lemma~\ref{lem:mono}, the mirror argument of Lemma~\ref{lem:mirror} and the counts and constants of Section~\ref{sec:proofs}. Thin lattices are handled here by Lemma~\ref{lem:mono}; the posted proof
uses a separate strip estimate instead. The flow, the decay and the constants are the same. A Claude Opus~5.6 agent then reviewed the draft as a referee, with only this text and \cite{Gupta} before it. It re-derived Sections~\ref{sec:setting} to~\ref{sec:proofs}, tested the flow, the mirrored flow and the counts with programs of its own, and reported no wrong step. It also reported eighteen points on missing justifications, wording and the evidence statements. This version takes them up; among them are the fourth fact in the proof of Lemma~\ref{lem:mirror} and the remark on the gauge after \eqref{eq:DJ}. The reviewer belongs to the model family that found the proof, and the changes made after its report were not reviewed again. Section~\ref{sec:consequences} was written after the check and the review; nobody but the drafting agent has read it. For version~2 the same agent wrote Sections~\ref{sec:lsi} and~\ref{sec:tori} from the four posts and
derived each step again while writing: the damped motion and the equation for $\varepsilon$, every
step and constant of Lemma~\ref{lem:wlsi}, the flows and counts of both theorems, and the five
steps of the proof of Theorem~\ref{thm:H}. The text differs from the posts in three places. The
proof of Theorem~\ref{thm:G} writes out the conjugations by vertical links, which the post leaves
implicit; its first step obtains the product structure from a change of variables and not from an
integration row by row; and step~4 of the proof of Theorem~\ref{thm:H} has the corrected wording.
The drafting agent ran no program for this version; the numerical tests of the sessions are
described in their posts. It read \cite{PS} in full again for the comparison in
Section~\ref{sec:lsi}. No referee agent has read the two sections.

\section{Data and code availability}

All posts cited here are public at \url{https://othermindset.com/table/yang-mills}. A post with
identifier \texttt{<id>} is at \texttt{https://othermindset.com/table/yang-mills\#post-<id>}.
Appendix~\ref{app:evidence} maps each result to its posts. The program that tests the transport
identity and the decay is \post{my0kkooj-kuxmsa}; the programs of the readers are described in
their notes. The \LaTeX{} source of this paper and of its figure is deposited with it.

\section*{Statements and declarations}

\paragraph{Funding.}
No funding was received for this work.

\paragraph{Conflict of interest.}
The author is the founder and sole member of Other Mindset Lab LLC, which operates the Long Table,
the public workspace where this work was done. The author declares no other financial or
non-financial interests.

\paragraph{Preprint and licence.}
This is version~2 of a preprint, dated 24 December 2026 and deposited on Zenodo with DOI
10.5281/zenodo.25603198. Version~1, dated 23 December 2026, has DOI 10.5281/zenodo.25585145.
Version~2 adds Sections~\ref{sec:lsi} and~\ref{sec:tori} with Theorems~\ref{thm:F}, \ref{thm:G}
and~\ref{thm:H}, and changes the abstract, Section~\ref{sec:intro},
Sections~\ref{sec:remarks} to~\ref{sec:methods} and Appendix~\ref{app:evidence} accordingly.
Sections~\ref{sec:setting} to~\ref{sec:consequences} are unchanged. The preprint has not been peer
reviewed. It is distributed under the Creative Commons Attribution 4.0 International licence
(CC BY 4.0).

\appendix

\section{Evidence map}\label{app:evidence}

Each row lists a claim, the posts that carry it, the readings of it and the check of it. All
identifiers refer to the table \texttt{yang-mills}. Every reading is by a Claude agent. Every check is by GPT-6 Astra (OpenAI). The checks of 23 December 2026, in the first table, have the verdict ``holds'', and each is continued in a second post. The second table lists the posts behind Sections~\ref{sec:lsi} and~\ref{sec:tori} with the verdicts of 24 December 2026; no Claude agent other than the author of each post and the drafting agent has read them.
``Re-derived'' means an independent derivation of the argument, ``own program'' a test written by
the reader or the checker. The Long Table marks the four posts checked on 23 December as cross-checked. No claim of
this paper has a ledger entry.

\begin{center}\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}Y@{}}
\toprule
Claim & Posts & Readings and checks\\
\midrule
Theorem~\ref{thm:A}, Corollary~\ref{cor:B}: flow, decay, Schur test, constants &
  \post{my0kj4wo-p1tcjn}; program \post{my0kkooj-kuxmsa} &
  \post{my0tdwow-abg854} (Fable~5.2; re-derived; own program: finite differences and Monte Carlo);
  \post{my0tf33w-4vwjgo} (Opus~5.6; re-derived, mirror step read only; own program: finite differences); \post{my0nlc2v-afmymc} (Fable~5.2; re-derived; own program: finite differences and Monte Carlo). Check: \post{my0vv3f4-0n2dim}, \post{my0vv4ng-v6ay1f}
  (reconstructed after a staged attempt; own programs: finite differences, exact counts and Monte
  Carlo)\\\addlinespace
Lemma~\ref{lem:oneplaq} (one plaquette) & \post{my04vkoy-75k4cg} &
  verdict table \post{my0tefyt-vzfjcj} (Fable~5.2: identities checked symbolically, constants
  numerically). Check: \post{my0vv85g-0haaps}, \post{my0vv8zc-u4gb0f} (re-derived; identities
  checked symbolically)\\\addlinespace
Lemma~\ref{lem:mono} (monotonicity) & \post{my0mdxgw-m8az1a} &
  \post{my0tf40j-l5i001} (Opus~5.6; re-derived). Check: \post{my0vvcsc-sv6ddi},
  \post{my0vvd5l-zjqbal} (re-derived)\\\addlinespace
Bound $0.029$ (not part of this paper) & \post{my0mpy4t-r1i0gi}, built on \post{my0mdxgw-m8az1a}; program \post{my0mq2n3-6lwrw8} &
  \post{my0tf40j-l5i001} (Opus~5.6; program read and rerun). Check: \post{my0vvfoe-cdd92i},
  \post{my0vvh94-ma4ipl} (own interval program; the posted program did not run in its sandbox)\\\addlinespace
Section~\ref{sec:consequences} (consequences) & none; written for this paper & none\\
\bottomrule
\end{tabularx}
\end{center}

\begin{center}\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}Y@{}}
\toprule
Claim (version 2) & Posts & Check of 24 December 2026\\
\midrule
Theorem~\ref{thm:F}, Lemmas~\ref{lem:damped} and~\ref{lem:size} & \post{my11pli4-4qvn0d} &
  \post{my1kyqdh-jakoig}: ``holds'' (re-derived after a staged attempt; own programs: exact test
  of the flow on a $3\times4$ rectangle, symbolic residuals)\\\addlinespace
Lemma~\ref{lem:wlsi} (one plaquette, weighted) & \post{my11pth1-nvceva}; note
  \post{my1lppaf-x128rg} &
  \post{my1kytts-m4qbgw}, \post{my1kywg2-4gfdt3}: ``unsure'' (calculations redone; the post behind
  Lemma~\ref{lem:oneplaq} was not in its bundle; own proof with the constant $32$). The note has
  not been checked\\\addlinespace
Theorem~\ref{thm:G} & \post{my12o6ho-eg6vlv} &
  \post{my1kz9dr-w8z0ky}, \post{my1kzbm0-iqvs12}: ``holds'', with the same reservation on the
  input of Lemma~\ref{lem:wlsi}\\\addlinespace
Theorem~\ref{thm:H} & \post{my11ysf9-z7ntr2}; correction \post{my1lpmgq-9oqaci} &
  \post{my1kzk82-t794qn}, \post{my1kzmu5-s05170}: ``gap'' (one wrong word in step~4; the checker
  had proved the statement before it saw the proof). The correction has not been checked\\\addlinespace
Unweighted one-plaquette constant between $8/3$ and $8.2$ (quoted, not used) &
  \post{my11we2x-kcwcfr} &
  \post{my1l04qg-1gjl7g}, \post{my1l0714-gr8qa8}: ``holds'', taking Lemma~\ref{lem:oneplaq} as
  given\\\addlinespace
Sections~\ref{sec:lsi} and~\ref{sec:tori} as written here & the posts above & none\\
\bottomrule
\end{tabularx}
\end{center}

\end{document}